\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,array,afterpage}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{maintheorem}{Theorem}

\numberwithin{equation}{section}

\theoremstyle{definition}

\newtheorem{convention}[theorem]{Convention}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\hol}{\operatorname{hol}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cK}{\mathcal{K}}

\title[Non-periodic perpendicular billiards]{Non-periodic perpendicular billiards in rational polygons of every odd denominator $N \geq 15$}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}

\begin{document}

\begin{abstract}
In a rational polygon with angles $\pi a_i/N$ in lowest terms, $N$ odd, the directions perpendicular to the sides form a single orbit
of the reflection group, the \emph{perpendicular class} $C$. For triangles with $N$ prime, $C$ is completely periodic. We show that no
condition on $N$ alone gives this for quadrilaterals. We construct a real-analytic family of convex quadrilaterals, with four
distinct angles, in which the billiard flow in a fixed direction returns to an interval as
the rotation by the fraction $4\sin^2 \theta$ of its length, for every real $\theta \in (0, \pi/14)$. At its rational points the
direction lies in $C$ and the rotation is irrational, so for every odd $N \geq 15$, in particular every prime $N \geq 17$, there are
such quadrilaterals of denominator $N$ whose perpendicular class contains a minimal component. On the other side, the triangle proof of the
length criterion (if no signed sum of the lengths of the swapped pairs vanishes, every regular path in $C$ meets a side at a right
angle: property $({\perp})$) extends verbatim to $k$-gons with $N$ odd. With it we show that for fixed angles $({\perp})$ fails either on a
null set of side lengths or on an open set. We prove $({\perp})$ at every side length for the trapezoids $(1, a, N - a, N - 1)\pi/N$, and at every
small corner cut of a polygon with no swapped pairs, in particular of every triangle of prime denominator.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:1}

A billiard path in a polygon that meets a side at a right angle retraces itself, and in a rational polygon every
path leaving a side at a right angle that avoids the vertices is periodic \cite[Proposition 1.8]{Bos92}, \cite[\S 5]{VGS92}. Let $\Pi$ be a simple polygon
with $k$ sides and angles $\pi a_1/N, \ldots, \pi a_k/N$, $\gcd(a_1, \ldots, a_k, N) = 1$, and $N$ odd. The directions perpendicular to the
sides, together with their images under the group generated by the reflections in the sides, form a single class $C$ of $2N$
oriented directions, the \emph{perpendicular class}. Boshernitzan conjectured, for triangles, that $C$ is \emph{completely
periodic}: every regular billiard path with direction in $C$ is periodic \cite[Conjecture 2.2(b)]{Bos92}.

A \emph{slot} is a vertex together with a direction of $C$ pointing into its angle, and its \emph{prong} is the billiard path leaving
the vertex in that direction, followed to the next vertex. A \emph{swapped pair} is a pair of distinct prongs, each the reverse
of the other, that meet no side at a right angle, and $p$ is their number (Figure~\ref{fig:slots}). For a triangle three statements are known: $C$ is
completely periodic when $p = 0$ \cite[Theorem 7.8]{SPO}; every regular path in $C$ meets a side at a right angle (property $({\perp})$)
when no signed sum of the swapped-pair lengths (coefficients $0, \pm 1$, not all $0$) vanishes \cite[Theorem 5.3]{Tri}; and when $N$ is prime, $p = 0$ \cite[Theorem 4.3]{Tri},
so the class is completely periodic. Boshernitzan stated the conjecture for triangles only, while the periodicity of
perpendicular paths \cite[Proposition 1.8]{Bos92} holds in every rational polygon. So polygons are the natural next case, and
they also test the triangle proof: they separate what in it is geometry from what is arithmetic. The first two statements
are geometry, and they survive verbatim. The third is arithmetic. It does not survive, and no condition on $N$ alone can
replace it.

\begin{maintheorem}[Theorem~\ref{thm:C}]\label{mthm:C}
Let $m \geq 1$ and $0 < x < \pi/(14m)$, and let $S_1(m; x)$ be the convex quadrilateral $V_0V_1V_2V_3$ with angles
\[ \bigl(\pi - (3m + 1)x,\ 4mx,\ \pi - (m + 1)x,\ 2x\bigr) \]
at $V_0, \ldots, V_3$ and $|V_0V_1| : |V_1V_2| : |V_2V_3| : |V_3V_0| = 2\sin x\cos mx : 2\sin x\cos 3mx : \sin 4mx : \sin 4mx$, placed with $V_0V_1$ along the
positive real axis and its vertices counter-clockwise. Under the billiard flow in direction $i\,e^{i(3m - 2)x}$, an interval of the side $V_3V_0$ returns to itself as the rotation by the fraction $4\sin^2(mx)$ of its length.
At $x = a\pi/N$, with $N$ odd, $\gcd(a, N) = 1$ and $N > 14ma$, this direction lies in the perpendicular class and the rotation is
irrational; so the quadrilateral with angles $(N - 3ma - a,\ 4ma,\ N - ma - a,\ 2a)\,\pi/N$ has a perpendicular class that is not
completely periodic: the paths through the interval fill a minimal component. It has four distinct angles.
\end{maintheorem}

Taking $m = a = 1$ gives such a quadrilateral at every odd $N \geq 15$, in particular at every prime $N \geq 17$. Nothing in the
construction is arithmetic. The invariant torus exists for every real $x$ in the range, and the odd denominators are the rational
points of the family, where the flow direction happens to lie in the perpendicular class; the proof never uses that $x/\pi$ is
rational. So the triangle theorem at prime $N$, which rests on the absence of swapped pairs, has no analogue for $k \geq 4$ that
depends on $N$ alone. By Proposition~\ref{thm:A} below, each of these quadrilaterals has at least two swapped pairs whose lengths
satisfy a signed relation. The proof is short and explains the torus. The diagonal $V_0V_2$ cuts the quadrilateral into a triangle, the
\emph{ear}, and an isosceles triangle with apex $2x$, and the isosceles half returns every path in the relevant directions to the
diagonal at the mirror-image point (Lemma~\ref{lem:mirror}). So the flow reduces to the ear, whose third side returns each path at
the mirror point instead of reflecting it (the ear's own billiard is completely periodic in this direction at every point computed,
Remark~\ref{rem:ear}), and four visits to the ear, each an
explicit affine map, compose to the rotation. The bound $mx < \pi/14$ is where the direction of one visit becomes parallel to a side of
the ear (at $m = 1$ it is also where Lemma~\ref{lem:mirror} stops applying to the passage of six reflections). Whether the class is completely periodic beyond it is Problem~2 of \S\ref{sec:9}.

The other two triangle statements survive. If no signed sum of the swapped-pair lengths of a $k$-gon with $N$ odd vanishes, convex
or not, the polygon has property $({\perp})$, and in particular its perpendicular class is completely periodic; this holds whenever
$p \leq 1$ (Proposition~\ref{thm:A}). This is an extension, not a new result: the proof of \cite[Theorem 5.3]{Tri} goes through
verbatim. We isolate its one step, the frontier lemma (Lemma~\ref{lem:frontier}), because \S\S\ref{sec:5}--\ref{sec:7} reuse it. The involution $\iota$ of the
unfolding that reverses the flow fixes exactly the side copies perpendicular to it, so a region of paths that never meet a side at a
right angle is bounded only by swapped connections, and integrating $dz$ over its boundary gives a signed relation among their
lengths. That relation is linear in the side lengths, so for fixed angles either it holds identically or it cuts out a hyperplane:
$({\perp})$ fails on a null set of side lengths or on a non-empty open set (Proposition~\ref{thm:B}). Whether the open case ever occurs
is the main question left open (\S\ref{sec:9}). Isolated failures, where the class stays completely periodic and a free cylinder
appears at a single shape, are easy to find (Remark~\ref{rem:01}); at such a failure each free component has on its frontier a
swapped connection that exists at no nearby shape (Corollary~\ref{cor:wall}). And $({\perp})$ can be proved along small corner cuts (a),
and at every side length in some families (b).

\begin{maintheorem}[Theorems~\ref{lem:Kplus} and~\ref{thm:trap2}]\label{mthm:D}
(a) Suppose $T$ has property $({\perp})$ and no prong of a swapped pair of $T$ ends at the vertex $V$ (for instance, $p(T) = 0$).
Then every sufficiently small cut of $V$ (along a segment making angles in $(\pi/N)\mathbb{Z}$ with the sides at $V$; cuts are defined in
\S\ref{sec:7.1}) has property $({\perp})$. Theorem~\ref{lem:Kplus} proves this under a weaker hypothesis.
(b) Every trapezoid with angles $(1, a, N - a, N - 1)\pi/N$, $N$ odd, $1 \leq a < N/2$, has property $({\perp})$ at every side length.
\end{maintheorem}

A triangle of prime denominator has $p = 0$ \cite[Theorem 4.3]{Tri}, so by (a) every sufficiently small corner cut of it, a
quadrilateral of the same prime denominator, has property $({\perp})$. The triangle theorem persists near triangles; Theorem~\ref{mthm:C}
shows it does not persist far from them. Part (b) follows from a criterion (Theorem~\ref{thm:trap}) whose hypotheses hold
automatically when no ray of $C$ crosses the trapezoid's middle strip more than twice (Theorem~\ref{thm:trap2}): then the set of
shapes where the prongs change is discrete, and Lemma~\ref{lem:flux} then rules out a free region anywhere.

\emph{Why odd $N$.} For odd $N$ the perpendicular directions are the odd multiples of $\pi/2N$. They form one orbit of the
reflection group, which acts on it freely, and the orbit contains no side direction. So a billiard path in $C$ has exactly two lifts to the
unfolding, exchanged by the involution that reverses the flow, and every saddle connection of the class that this involution does
not fix comes from a swapped pair (\S\ref{sec:2}). At even $N$ the perpendicular directions form two classes, each containing side
directions, every swapped pair lifts to two pairs of equal length, and the length criterion fails: the triangle $(7, 8, 15)\pi/30$
has a perpendicular class with $p = 1$ that is not completely periodic \cite{DR22}, \cite[\S 9]{SPO}, \cite[\S 1]{Tri}. The reversing involution
also makes $C$ a test case for reversible flows: the conclusion of Proposition~\ref{thm:A} is that every periodic orbit and saddle connection
in $C$ is symmetric, the property studied by Vorobets and by Pazi and Rom-Kedar (below).

\emph{Related work.} Periodic directions are dense on every rational billiard surface \cite{Mas86}, and periodic orbits are dense
in phase space \cite{BGKT98}. Complete periodicity of a direction asks for much more. Veech's dichotomy gives it in every
periodic direction of a lattice surface \cite{Vee89}, and Calta \cite{Cal04} and McMullen \cite{McM03} found the surfaces of genus two
with this property in every periodic direction. The perpendicular class is a single direction class chosen by the polygon,
not by the surface's affine symmetries, and the unfoldings here are in general not lattice surfaces. The conclusion of
Proposition~\ref{thm:A}, that every periodic orbit and saddle connection in the class is symmetric, was proved by Vorobets for
three families of lattice surfaces, by means of their affine symmetries \cite[Proposition 2.2]{Vor97}. For reversible interval
exchanges, Pazi and Rom-Kedar show that a periodic interval is either symmetric or exchanged with a disjoint mirror copy
\cite[Proposition 3.8]{PRK26}, the dichotomy between invariant and free cylinders used here.

The mechanism behind Theorem~\ref{mthm:C}, a return map that exchanges two intervals and hence is a rotation
with a trigonometric rotation number, persisting on an interval of the parameter (angles and side lengths together), is classical. Galperin \cite{Gal83} used it to build
convex polygons with non-periodic, non-dense trajectories; his rational examples have an angle $3\pi/4$ (so $N$ is even), and the direction is
not perpendicular to a side (in his hexagon it is parallel to one). Slipantschuk, Bandtlow and Just \cite{SBJ24} found such a rotation in isosceles triangles, on an
interval of base angles, and deduced non-periodic, non-dense trajectories at the irrational angles of that interval; and McMullen \cite{McM15} studied bifurcations of periodicity in families with fixed absolute periods. What is
new here is a family whose flow direction is perpendicular-class at every rational point, which gives a non-periodic perpendicular
class at every odd, and every prime, $N \geq 15$. Proposition~\ref{thm:B} resembles dichotomies for interval
exchanges under linear restrictions \cite{DS17}. Its last step, that a relation among periods holding on an open set of polygons holds on
all of them, is linear algebra here; for general deformations of unfoldings it is \cite[Lemma 6.3]{MW18}.

\emph{Organisation.} \S\ref{sec:2} sets up the unfolding, the involution and the prong criterion (complete
periodicity if and only if every prong ends at a vertex) in $k$-gons. \S\ref{sec:4} proves the length criterion, \S\ref{sec:5} varies the side lengths (the null-or-open
dichotomy and isolated failures), \S\ref{sec:6} proves Theorem~\ref{mthm:C}, and \S\ref{sec:7} proves
Theorem~\ref{mthm:D}. Appendix~\ref{app:B} describes the computations.
\section{Setting}\label{sec:2}

\begin{table}[p]
\centering\footnotesize
\begin{tabular}{@{}>{\raggedright}p{0.22\textwidth}>{\raggedright}p{0.53\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\toprule
symbol & meaning & where\tabularnewline
\midrule
$N$, $a_i$, $k$ & odd denominator, angles $\pi a_i/N$, number of sides & \S\ref{sec:2}\tabularnewline
$\Pi$, $V_i$, $\sigma_i$ & the polygon, its vertices, its sides $\sigma_i = V_iV_{i+1}$ & \S\ref{sec:2}\tabularnewline
$D_N$ & the group of linear parts of the reflections in the sides & Lemma~\ref{lem:group}\tabularnewline
$C$, $\omega$ & the perpendicular class; a fixed direction in it & \S\ref{sec:2}\tabularnewline
slot, prong, swapped pair & vertex with a direction of $C$ into its angle; the path from it to the next vertex; two prongs, each the reverse of the other, meeting no side at a right angle & \S\ref{sec:2}\tabularnewline
$p$, $s'$ & number of swapped pairs; number of prongs that never reach a vertex & \S\ref{sec:2}\tabularnewline
$X$, $\Sigma$, $X^\circ$, $F_\omega$ & the unfolding, its marked points, $X \setminus \Sigma$, the foliation in direction $\omega$ & \S\ref{sec:2}\tabularnewline
$\iota$, $\bar r$, $\Fix(\iota)$ & the flow-reversing involution, its linear part, its fixed set (the vertical arcs) & \S\ref{sec:2}, Lemma~\ref{lem:four}\tabularnewline
blocked, swapped & a saddle connection with $\iota(e) = e$, or with $\iota(e) \neq e$ & Lemma~\ref{lem:four}\tabularnewline
$\{\gamma_i, \iota\gamma_i\}$, $\lambda_i$ & the $i$th pair of swapped connections, its length & Lemma~\ref{lem:four}, Thm~\ref{thm:A}\tabularnewline
$\cK$, $\cF$ & closure of the invariant cylinders; the free region $X^\circ \setminus \cK$ & \S\ref{sec:2}\tabularnewline
$({\perp})$ & every regular path in $C$ meets a side at a right angle & \S\ref{sec:2}\tabularnewline
$n_i^+$, $n_i^-$ & members of the $i$th pair on $\partial W$ with $W$ on their left, right & \eqref{eq:balance}\tabularnewline
$L$, $\mathcal{L}$, $U$, $B$ & side lengths; the space of closing $L$; simple polygons; where $({\perp})$ fails & \S\ref{sec:5}\tabularnewline
$S_1(m; x)$, $x$, $\theta$ & the quadrilaterals of Theorem~\ref{mthm:C}, $x = a\pi/N$; $\theta = mx$ & \S\ref{sec:6}\tabularnewline
$E$, $\Delta$; $S_2, S_4, S_6$; $J'$, $h_0$, $h_1$ & the ear and the isosceles half of $S_1(m; x)$; the states of a path entering $E$; the section on $V_0V_2$ and its cut & proof of Thm~\ref{thm:C}\tabularnewline
$J = J_0 \cup J_1$, $W_0$, $W_1$ & the return interval and the words its two parts follow & Thm~\ref{thm:C}\tabularnewline
$d_N$ & $|(\mathbb{Z}/N\mathbb{Z})^\times|/2$ & Rem.~\ref{rem:onset}\tabularnewline
\bottomrule
\end{tabular}
\caption{Notation used throughout. A few letters are also reused locally, with the meaning fixed where they appear:
$\tau$ (a transverse width, Lemma~\ref{lem:flux}),
$W$ (a free component), $T$ (a triangle; a time, Lemma~\ref{lem:flux}; a polygon,
\S\ref{sec:7.1}), $Q$ (a quadrilateral, Remark~\ref{rem:noFold}; a vector and an $N$-gon, \S\ref{sec:7.2}) and
$s$ (a distance or cut size; $\sin^2 x$, Remark~\ref{rem:onset}; a variable, Appendix~\ref{app:B}).}\label{tab:notation}
\end{table}
\afterpage{\clearpage}

We extend the setting of \cite[\S\S 2, 4, 7]{SPO} from triangles to polygons, and say at each step what changes. Table~\ref{tab:notation} collects the notation. Most of it
holds verbatim; the two exceptions are non-convex vertices (Convention~\ref{conv:reflex}) and the group generated by the
reflections (Lemma~\ref{lem:group}).

\textbf{The polygon.} $\Pi$ is a simple polygon with vertices $V_1, \ldots, V_k$ in counter-clockwise order, side $\sigma_i = V_iV_{i+1}$
(indices mod $k$), and interior angle $\pi a_i/N$ at $V_i$, with $a_i$ a positive integer, $a_i \neq N$, $\gcd(a_1, \ldots, a_k, N) =
1$ and $\sum_i a_i = (k - 2)N$. Non-convex polygons are allowed: $a_i > N$ at a reflex vertex. Throughout, $N$ is odd.

\begin{lemma}\label{lem:group}
Let $D_N$ be the group generated by the linear parts $r_1, \ldots, r_k$ of the reflections in the sides. Then $D_N$ is the
dihedral group of order $2N$. With $\sigma_1$ horizontal the direction of $\sigma_i$ is a multiple of $\pi/N$, the reflection axes
of $D_N$ are the multiples of $\pi/N$, and the rotations in $D_N$ are the rotations by multiples of $2\pi/N$.
\end{lemma}

\begin{proof}
With $\sigma_1$ horizontal, turning from $\sigma_i$ to $\sigma_{i+1}$ changes the direction by $\pi - \pi a_{i+1}/N$, so the direction of
$\sigma_i$ is $m_i\pi/N$ with $m_{i+1} \equiv m_i - a_{i+1} \pmod N$ (directions of lines are taken mod $\pi$). The product $r_{i+1}r_i$ is
the rotation by $2(m_{i+1} - m_i)\pi/N = -2a_{i+1}\pi/N$ (mod $2\pi$). These generate the rotations by multiples of $2\gcd(a_1, \ldots,
a_k, N)\pi/N = 2\pi/N$ (there are integers $c_i, c$ with $\sum_i c_ia_i + cN = 1$, and every product $r_ir_j$ is a product of
consecutive ones). Adding one reflection gives the dihedral group of order $2N$, whose $N$ reflection axes are the multiples of
$\pi/N$.
\end{proof}

\textbf{The class.} The directions perpendicular to the sides are the odd multiples of $\pi/2N$; these $2N$ oriented directions
form a single $D_N$-orbit, the \emph{perpendicular class} $C$, on which $D_N$ acts freely (no reflection axis is an odd multiple of
$\pi/2N$), and no side direction lies in $C$ \cite[Remark 2.1]{Tri}: side directions are multiples of $\pi/N$, that is even
multiples of $\pi/2N$. Every side is perpendicular to a direction of $C$.

\begin{convention}\label{conv:reflex}
A billiard path that reaches a vertex stops there. At a reflex vertex a straight path can pass \emph{through} the vertex
with $\Pi$ on both sides; it too counts as reaching the vertex (on the surface below, the vertex is a cone point of angle
greater than $2\pi$, and a leaf through it is a separatrix).
\end{convention}

A \emph{slot} is a pair $(V, u)$ with $V$ a vertex and $u \in C$ strictly inside the angle at $V$; its \emph{prong} is the billiard
path leaving $V$ along $u$, followed until it first reaches a vertex. A \emph{swapped pair} is a pair of distinct prongs, each the
reverse of the other, that meet no side at a right angle. Let $p$ be the number of swapped pairs, $s'$ the number of
prongs that never reach a vertex. Figure~\ref{fig:slots} shows them in a quadrilateral. A prong that meets a side at a right angle
retraces itself and returns to its vertex.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_slots.pdf}
\caption{Slots and prongs in $\Pi_{17} = S_1(1; \pi/17) = (13, 4, 15, 2)\pi/17$, to scale. Grey ticks: the $34$ slots, the directions of $C$ pointing into
the angle at each vertex ($a_i$ of them at $V_i$). Green: the prong from $V_2$ that meets $V_0V_1$ at a right angle ($\times$). Red: a swapped
pair, the prong from $V_0$ to $V_2$ after reflections in $\sigma_2$ and $\sigma_3$, and its reverse; it is a chord of the run across the fan at $V_3$
(Remark~\ref{rem:onset}). Dashed: the first nine segments of a prong that reaches no vertex within $400$ reflections.}\label{fig:slots}
\end{figure}

\textbf{The surface.} Let $X$ be the unfolding of $\Pi$ \cite{FK36, ZK75}, \cite[\S 1]{MT02}: copies $(\Pi, g)$, $g \in D_N$, with $(x, g)$ glued to $(x, gr_i)$ for $x$ on
$\sigma_i$. It is a translation surface, connected since the $r_i$
generate $D_N$. As $D_N$ acts freely and transitively on $C$, a billiard path with directions in $C$ has exactly two lifts to leaves of
directions $\pm\omega$ (at even $N$, where $-1 \in D_N$, it has more). Mark every image of a vertex and let $\Sigma$ be the set of marked points; a reflex vertex gives cone points of
angle greater than $2\pi$. Fix $\omega \in C$ and let $F_\omega$ be the foliation of $X$ in direction $\omega$. Let $\bar r \in D_N$ be the
reflection with $\bar r\omega = -\omega$ and $\iota(x, g) \coloneqq (x, \bar rg)$: left multiplication commutes with the gluing, so $\iota$ is an
orientation-reversing isometric involution of $X$ with linear part $\bar r$, preserving $F_\omega$ and reversing its direction: a
\emph{reversing symmetry} of the flow in the sense of \cite{LR98}.

The next lemma collects the facts of \cite[\S 7]{SPO} that \cite{Tri} uses. We give the proofs at odd $N$, where they are shorter
than in \cite{SPO} (there are no fixed side copies parallel to $\omega$), so that nothing here rests on \cite{SPO}. They use only that
$\iota$ is a foliation-preserving isometric involution of a connected translation surface, that $D_N$ acts freely on $C$, and
that side copies are geodesic segments meeting only at marked points.

\begin{lemma}\label{lem:four}
\leavevmode
\begin{enumerate}
\tightlist
\item[(F)] $\Fix(\iota)$ is the union of the side copies perpendicular to $\omega$ (the \emph{vertical arcs}: we draw $\omega$
  horizontal) and their endpoints; no interior point of a copy is fixed. Vertical arcs exist.
\item[(T)] A saddle connection $e$ of $F_\omega$ either satisfies $\iota(e) = e$ and meets $\Fix(\iota)$ exactly at its
  midpoint, on a vertical arc ($e$ is \emph{blocked}), or $\iota(e) \neq e$ ($e$ is \emph{swapped}). A saddle connection through an interior point
  of a vertical arc is blocked. (That every saddle connection might be blocked, which is $p = 0$ by (D), was
  suggested by Delecroix \cite{Del22} as a possible explanation of Boshernitzan's conjecture.)
\item[(R)] Almost every point of a vertical arc lies on a closed leaf, and a saddle
  connection meeting the interior of a vertical arc has a cylinder on each side.
\item[(D)] The saddle connections of $F_\omega$ are the lifts of the vertex-to-vertex billiard paths with
  directions in $C$; the two lifts of one path are exchanged by $\iota$, and coincide if and only if the path meets a side
  at a right angle. So the swapped saddle connections form exactly $p$ pairs $\{\gamma_i, \iota\gamma_i\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
These are \cite[Lemmas 7.1--7.3, 7.5, Corollary 7.4]{SPO}; the proofs of (T) and (R) there repeat those of \cite[Lemmas 3.3, 7.2]{Neck}
for right triangles, and (R) is also a case of \cite[Proposition 2.1]{Vor97}.

(F) $\iota(x, g) = (x, g)$ forces $x$ to lie on a side $\sigma$ with $\bar rg = gr_\sigma$, i.e.\ $gr_\sigma g^{-1} = \bar r$, which says that the
developed copy $(\sigma, g)$ is perpendicular to $\omega$. A fixed marked point is an endpoint of a fixed copy, since an
orientation-reversing isometric involution of a cone of any angle fixes exactly two rays. A copy $(\sigma, g)$ with
$g$ carrying the inward normal of $\sigma$ to $\omega$ is a vertical arc.

(T) Vertical arcs are transverse to $F_\omega$, so no saddle connection lies in $\Fix(\iota)$. If $\iota(e) = e$, then $\iota$ restricts to an
isometric involution of the arc $e$ that reverses its direction, since $\iota$ reverses $\omega$; it fixes exactly the midpoint of $e$,
which is not a marked point and so, by (F), lies in the interior of a vertical arc. Conversely, if $e$ passes through an interior
point $y$ of a vertical arc, then $\iota(e)$ is a saddle connection through $y = \iota(y)$ parallel to $e$, so $\iota(e) = e$.

(R) Let $\kappa$ be a vertical arc. At $x \in \kappa$ the derivative of $\iota$ fixes the tangent of $\kappa$ and negates $\omega$. Let $\tilde\kappa = \kappa \times \{\pm\}$
be $\kappa$ with a choice of direction along the leaf, $\rho$ the first-return map on $\tilde\kappa$ (defined almost everywhere, by Poincar\'e
recurrence) and $\varsigma(x, d) = (x, \bar d)$. Time reversal gives $\rho\varsigma\rho = \varsigma$. The involution $\iota$ carries the leaf segment from $(x, d)$ to
its first return onto the one from $(x, \bar d)$, and fixes both ends, which lie on $\kappa$; so $\rho\varsigma = \varsigma\rho$. Hence $\rho^2 = \mathrm{id}$: the leaf
from $x$ comes back to $x$ in its original direction after two returns, so it is closed. For the second statement: there are
finitely many saddle connections in direction $\omega$, so near a point where a saddle connection $e$ crosses the interior of $\kappa$ the
points of $\kappa$ on either side lie in the regions beside $e$, and almost all of them lie on closed leaves; so both regions are cylinders.

(D) A leaf meeting a side copy at an interior point crosses it transversally, since no side direction is in $C$; so a saddle
connection projects to a vertex-to-vertex billiard path with directions in $D_N\omega = C$, a leaf through a reflex vertex being a
separatrix (Convention~\ref{conv:reflex}), and every such path lifts. The lifts of a path leaving $V$ along $u \in C$ start in the copies
with $gu = \pm\omega$, which are $g_1$ ($g_1u = \omega$) and $\bar rg_1$, unique because $D_N$ acts freely on $C$; they are exchanged by $\iota$. An
$\iota$-invariant lift is blocked, so by (T) it crosses a vertical arc at its midpoint, which is a right-angle collision of the path.
Conversely a right-angle collision is a crossing of the interior of a vertical arc, and by (T) the lift is then invariant.
\end{proof}

\textbf{Property $({\perp})$ and the free region.} A cylinder of $F_\omega$ is \emph{invariant} if $\iota$ maps it to itself and
\emph{free} otherwise. Let $X^\circ \coloneqq X \setminus \Sigma$, $\cK$ the closure in $X^\circ$ of the union of the invariant cylinders, and $\cF \coloneqq
X^\circ \setminus \cK$ the \emph{free region}. The class has \emph{property $({\perp})$} if every regular billiard path with direction in $C$
meets a side at a right angle; it is then completely periodic \cite[Proposition 1.8]{Bos92}. In Boshernitzan's terms, $({\perp})$ says
that every regular orbit with direction in $C$ is \emph{symmetric} \cite{Bos92}. The flow $F_\omega$ decomposes $X$ into finitely many
cylinders and minimal components, bounded by finitely many saddle connections in direction $\omega$ \cite[\S 11.4]{Str84},
\cite[\S 5]{MT02}. The next two lemmas are \cite[Lemmas 5.1, 5.2]{Tri}; we repeat the short proofs, which use only
Lemma~\ref{lem:four}.

\begin{lemma}\label{lem:sides}
Orient each saddle connection along $\omega$. If $e$ is a saddle connection and $e^\ast$ the saddle connection $\iota(e)$ oriented
along $\omega$, then $\iota$ maps the left side of $e$ to the left side of $e^\ast$, and the right to the right.
\end{lemma}

\begin{proof}
In a flat chart with $\omega = \partial_x$ the map $\iota$ is $(x, y) \mapsto (-x + c, y + c')$, its linear part $\bar r$ fixing the
direction perpendicular to $\omega$. It sends $e = \{y = 0\}$ to $\{y = c'\}$ and the left side $\{y > 0\}$ to $\{y > c'\}$, the left side of
$\{y = c'\}$ oriented along $\omega$.
\end{proof}

\begin{lemma}\label{lem:inv}
(a) An open cylinder or minimal component of $F_\omega$ that meets $\Fix(\iota)$ is an invariant cylinder; every closed leaf of an
invariant cylinder is mapped to itself and crosses $\Fix(\iota)$ twice. (b) Both regions beside a blocked saddle connection
are invariant cylinders. (c) No swapped saddle connection meets $\Fix(\iota)$ in its interior. (d) $\Fix(\iota) \cap X^\circ \subseteq \cK$.
(e) Property $({\perp})$ holds if and only if $\cF = \emptyset$.
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:four}(R) almost every point of $\Fix(\iota)$ inside the region lies on a closed leaf, so the region is a cylinder;
such a leaf passes through a fixed point of $\iota$, and $\iota$ maps it to a leaf through the same point, so to itself; so $\iota$ maps the
cylinder to itself. On an invariant cylinder, with coordinates $(\vartheta, y)$, $\vartheta$ along the leaves and $y \in (0, w)$
across, $\iota$ is $(\vartheta, y) \mapsto (c - \vartheta, \phi(y))$ with $\phi$ an isometry of $(0, w)$, increasing by Lemma~\ref{lem:sides}; so $\phi$
is the identity, every leaf is invariant, and $\iota$ reverses each leaf, fixing exactly two of its points. (b) By Lemma~\ref{lem:four}(T) the
vertical arc through the midpoint crosses the connection and enters both regions; apply (a). (c) A point of $\Fix(\iota)$ in the
interior of $e$ also lies on $\iota(e)$, and distinct parallel saddle connections share no interior point. (d) A point of
$\Fix(\iota) \cap X^\circ$ is an interior point of a vertical arc. It lies either in an open region, which meets $\Fix(\iota)$ and so is an
invariant cylinder by (a), or on a saddle connection crossing the arc, which is blocked by (c) and so bounds invariant
cylinders by (b). (e) A right-angle collision with a side is a crossing of a side copy perpendicular to $\omega$, that is of a
vertical arc. If $\cF = \emptyset$, every regular leaf lies in an open invariant cylinder and crosses a vertical arc by (a). If
$\cF \neq \emptyset$, it contains a regular leaf (there are finitely many separatrices), which by (d) never meets $\Fix(\iota)$.
\end{proof}


\begin{proposition}[the prong criterion]\label{thm:cert}
The perpendicular class is completely periodic if and only if every prong reaches a vertex ($s' = 0$). The boundary of
every minimal component of $F_\omega$ contains a lift of a prong of a swapped pair. In particular, $p = 0$ implies complete periodicity.
\end{proposition}

\begin{proof}
These are \cite[Proposition 7.6, Theorem 7.8]{SPO}; at odd $N$ the second needs less. A direction on a flat surface with marked
points is completely periodic if and only if every separatrix closes into a saddle connection. If all close, a component of the
complement of the saddle connections contains no marked point (it would emit a separatrix), and its corners have angle $\pi$
(a larger corner would emit one too); so it is flat with geodesic boundary, of Euler characteristic $0$ by Gauss--Bonnet, and,
being orientable and foliated parallel to its boundary, a cylinder. Conversely, in a cylinder decomposition a leaf from a marked
point runs along the boundary of a cylinder and reaches a marked point. By Lemma~\ref{lem:four}(D) the separatrices of $F_\omega$ are the lifts of the
prongs, which gives the first statement.

Let $\Omega$ be a minimal component. Its frontier in $X^\circ$ is a finite union of saddle connections \cite[\S 11.4]{Str84}. None is
blocked, since a blocked connection has a cylinder on each side (Lemma~\ref{lem:four}(T), (R)); so each is swapped. If there were none, $\Omega$
would be open and closed in $X^\circ$, which is connected, so $\Omega = X^\circ$. But $X^\circ$ contains the interior of a vertical arc
(Lemma~\ref{lem:four}(F)), almost all of whose points lie on closed leaves (Lemma~\ref{lem:four}(R)), and a minimal component contains no closed leaf.
So $\partial\Omega$ contains a swapped connection, which by Lemma~\ref{lem:four}(D) is a lift of a prong of a swapped pair. If $p = 0$ there is none, so there is no minimal component, and $F_\omega$ decomposes into cylinders.
\end{proof}

\section{The length criterion}\label{sec:4}

\begin{figure}[t]
\centering
\includegraphics[width=0.85\textwidth]{fig_thmA.pdf}
\caption{Lemma~\ref{lem:frontier}, schematically, with $\omega$ pointing right. A component $W$ of the free region is
bounded by swapped connections, each with an invariant cylinder (in $\cK$, crossed by a vertical arc of $\Fix(\iota)$) on its other
side; here $\gamma$ has $W$ on its right. The involution $\iota$ reverses both the orientation and $\omega$, so it maps the left side of
$\gamma$ to the left side of $\iota(\gamma)$ (Lemma~\ref{lem:sides}). So $\iota(\gamma)$ has $\iota(W)$ on its right and $\cK$ on its left, and when
$\iota(W) \neq W$ it is not on the frontier of $W$. Each pair thus has at most one member on $\partial W$, and Stokes' theorem gives a
signed relation among the lengths.}\label{fig:thmA}
\end{figure}

\begin{lemma}[the frontier]\label{lem:frontier}
Suppose the free region $\cF$ is non-empty, and let $W$ be a component of it.
\begin{enumerate}
\tightlist
\item[(a)] The frontier of $W$ in $X^\circ$ is a non-empty finite union of swapped connections, each with $W$ on one side and $\cK$ on the other.
\item[(b)] Orient every saddle connection along $\omega$, and let $n_i^+$, $n_i^-$ be the numbers of members of the $i$th pair $\{\gamma_i, \iota\gamma_i\}$ on $\partial W$
  with $W$ on their left and on their right. Then
  \begin{equation}\label{eq:balance}
  \sum_i (n_i^+ - n_i^-)\,\lambda_i = 0.
  \end{equation}
\item[(c)] The coefficients $n_i^+ - n_i^-$, halved if $\iota W = W$, lie in $\{-1, 0, 1\}$ and are not all $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is the step of \cite[Theorem 5.3]{Tri}; we give it in full, since \S\S\ref{sec:5}--\ref{sec:7} reuse it.

(a) The flow $F_\omega$ decomposes $X$ into cylinders and minimal components bounded by the finitely many
saddle connections in direction $\omega$. The invariant cylinders lie in $\cK$, the other components in $\cF$, so $W$ is open and
flow-invariant, and its frontier in $X^\circ$ is a finite union of saddle connections, each with an invariant
cylinder on one side; a connection with $\cF$ on both sides lies in $\cF$ and so in $W$. The frontier is non-empty: $X^\circ$ is
connected, and $\cK \neq \emptyset$, since almost every point of a vertical arc lies on a closed leaf (Lemma~\ref{lem:four}(R)), whose cylinder
meets $\Fix(\iota)$ and is therefore invariant. A blocked connection meets the interior of a vertical arc and has a cylinder on each side
(Lemma~\ref{lem:four}(R)); the arc crosses the connection and enters both, so both meet $\Fix(\iota)$ and are invariant; it is not on the frontier. So the frontier consists of swapped
connections, each with $W$ on one side and $\cK$ on the other.

(b) With $\hol(e) = |e|\,\omega$, Stokes' theorem for the closed form $dz$ on the closure of $W$, a finite union of polygons cut from the
copies, gives $\sum_{e \subset \partial W} \pm\hol(e) = 0$, with $+$ when $W$ lies on the left of $e$. Both members of a pair have length $\lambda_i$, as
$\iota$ is an isometry, which gives \eqref{eq:balance}.

(c) (Figure~\ref{fig:thmA}.) The involution $\iota$ reverses both the orientation of $X$ and the direction $\omega$, so it maps the left side of $e$ to the
left side of $\iota(e)$ (Lemma~\ref{lem:sides}). If $\iota W \neq W$ and $\gamma_i \subset \partial W$ has $W$ on its left and $\cK$ on its right, then
$\iota\gamma_i$ has $\iota W$ on its left and $\iota\cK = \cK$ on its right, so $\iota\gamma_i \not\subset \partial W$; likewise with left and right exchanged. So each
pair has at most one member on $\partial W$, and $n_i^+ - n_i^- \in \{-1, 0, 1\}$. If $\iota W = W$, then $\gamma_i \subset \partial W$ if and only if $\iota\gamma_i \subset
\partial W$, with $W$ on the same side of both, so $n_i^+ - n_i^- \in \{-2, 0, 2\}$; halve. In both cases the coefficients are not all $0$,
because the frontier is non-empty. No step uses convexity: a leaf through a reflex vertex is a separatrix (Convention~\ref{conv:reflex}).
\end{proof}

\begin{proposition}[the length criterion; {\cite[Theorem 5.3]{Tri}} for $k = 3$]\label{thm:A}
Let $N$ be odd and $\lambda_1, \ldots, \lambda_p$ the lengths of the swapped pairs of the perpendicular class of $\Pi$. If
$\sum_i \varepsilon_i\lambda_i \neq 0$ for every $\varepsilon \in \{-1, 0, 1\}^p \setminus \{0\}$, then the class has property $({\perp})$: every regular billiard
path with direction in $C$ meets a side at a right angle, the class is completely periodic, and every cylinder of
$F_\omega$ is invariant. In particular this holds whenever $p \leq 1$.
\end{proposition}

\begin{proof}
If $\cF \neq \emptyset$, Lemma~\ref{lem:frontier} gives a signed relation among $\lambda_1, \ldots, \lambda_p$, contrary to the hypothesis. So $\cF = \emptyset$,
which is $({\perp})$ by Lemma~\ref{lem:inv}(e); complete periodicity follows (\S\ref{sec:2}), and every cylinder is invariant, since a free cylinder
would be a non-empty open subset of $\cF$. For $p = 0$ there is nothing to relate, and for $p = 1$ the only relations are $\pm\lambda_1 = 0$.
\end{proof}

\begin{remark}\label{rem:homology}
As in \cite[Remark 5.5]{Tri}, the balance holds in $H_1(X, \Sigma; \mathbb{Z})$, so the conclusion also holds if there is no signed
relation among the \emph{classes} of the $2p$ swapped connections. This form is the one that persists under deformation
(proof of Proposition~\ref{thm:B}).
\end{remark}

\section{Deforming the side lengths}\label{sec:5}

For fixed angles the side lengths $L = (L_1, \ldots, L_k)$ vary in the space $\mathcal{L} \subset \mathbb{R}^k$ of vectors that close up,
$\sum_i L_i u_i = 0$ with $u_i$ the unit direction of $\sigma_i$; $\dim \mathcal{L} = k - 2$. Let $U \subset \mathcal{L}$ be the open set of $L$ for which the
polygon $\Pi_L$ is simple with all $L_i > 0$, and $B \subseteq U$ the set where $({\perp})$ fails.

\begin{proposition}[null or open]\label{thm:B}
Fix odd-$N$ angles with $k \geq 4$. There is a Lebesgue-null set $Z \subset U$ with $B \setminus Z \subseteq \operatorname{int}_U B$. At every $L \in B \setminus Z$
the frontier of a free region carries a signed relation among swapped-pair lengths that holds identically on $\mathcal{L}$. Hence
either $({\perp})$ holds for almost every side-length vector with these angles, or it fails on a non-empty open set of them.
\end{proposition}

\begin{proof}
A saddle connection of $F_\omega$ is a finite word $w$ (start vertex, slot, the sequence of sides met, end vertex). For fixed
angles its holonomy $H_w(L)$ is $\mathbb{R}$-linear in $L$: it is a sum $\sum \pm gL_su_s$ along a boundary path of the developed
copies. Realising $w$ at $L$ requires $H_w(L)$ to be parallel to the direction $\omega_w$ fixed by the slot --- one linear
equation --- and finitely many strict inequalities (the segment stays in its corridor of copies and misses every
vertex). If the equation does not hold identically on $\mathcal{L}$, the realisation set of $w$ lies in a hyperplane of $\mathcal{L}$. There
are countably many words, so the union $Z$ of these hyperplanes, over the words whose equation is not an identity, is
null.

\emph{Openness.} Let $L \in B \setminus Z$ and let $W$ be a component of $\cF$ at $L$. Its frontier consists of swapped connections
(Lemma~\ref{lem:frontier}(a)). Each satisfies its direction equation identically, since $L \notin Z$, and its inequalities
strictly, so it persists, still swapped, on a connected neighbourhood $O$ of $L$. For $L' \in O$ identify $\Pi_L$ and $\Pi_{L'}$ by a
homeomorphism taking each side onto the same-labelled side; since the gluing and $\iota$ act only on copy labels, this
induces a homeomorphism $X_L \to X_{L'}$ preserving copies, side copies and marked points and commuting with $\iota$. The persisting
connections cross the same side copies at interior points, two of them never meet (distinct parallel saddle
connections), so their crossing points keep their order along each side copy. Choose on each side copy a monotone
homeomorphism matching the crossing points, one per side copy so that it agrees across the gluing, and extend it over
each disc cut out of a copy by the connections. This gives a homeomorphism $\Phi\colon X_L \to X_{L'}$ commuting with $\iota$ and
carrying the connections at $L$ onto those at $L'$. Then $\Phi(W)$ is a component of the complement of the connections at $L'$,
open and invariant under the flow (its frontier consists of saddle connections in direction $\omega$), and it misses every vertical
arc, because $W$ does ($\Fix(\iota) \cap X^\circ \subseteq \cK$, Lemma~\ref{lem:inv}(d)) and $\Phi$ fixes every side copy setwise. So the
regular leaves in $\Phi(W)$ meet no side at a right angle, and $L' \in B$.

\emph{Identity.} By Lemma~\ref{lem:frontier}(b) the frontier of $W$ carries a relation $\sum_e \varepsilon_e [e] = 0$ in
$H_1(X_L, \Sigma; \mathbb{Z})$ with every $\varepsilon_e = \pm 1$ (Remark~\ref{rem:homology}). Its push-forward by $\Phi$ is the corresponding relation at $L'$, and
the period of $\Phi_*[e]$ at $L'$ is $H_{w_e}(L')$; so $\sum_e \varepsilon_e H_{w_e}$ vanishes on $O$, hence on $\mathcal{L}$ by linearity. Each $H_{w_e}$ is
parallel to $\omega$ identically, and the two members of a pair $\{\gamma_i, \iota\gamma_i\}$ have the same length on $O$, hence on $\mathcal{L}$. Grouping the
pairs gives $\sum_i (n_i^+ - n_i^-)\lambda_i \equiv 0$ on $\mathcal{L}$, where $n_i^+$, $n_i^-$ count the frontier connections of the $i$th pair with $W$ on their
left and on their right. By Lemma~\ref{lem:frontier}(c), the coefficients $n_i^+ - n_i^-$ (halved if
$\iota W = W$) lie in $\{-1, 0, 1\}$ and are not all zero. This is a signed relation among the lengths, as linear forms on $\mathcal{L}$.
\end{proof}

Proposition~\ref{thm:B} does not say which alternative occurs. It reduces Problem~1 of \S\ref{sec:9} to one question: can a free
region have a frontier whose connections all persist, with a signed relation among their lengths that holds identically?

\begin{remark}\label{rem:01}
(a) For $k = 3$ the space $\mathcal{L}$ is a line and the statement is empty ($B = \emptyset$ or $B = U$, by scaling).
(b) The hypothesis of Proposition~\ref{thm:A} cannot be dropped, even where the class stays completely periodic. The exact
flow decomposition finds free cylinders at countably many shapes of quadrilateral families (Table~\ref{tab:comp}, rows 2--3), the signed relation
supplied by a mirror (kites, such as the rhombus $(3, 2, 3, 2)\pi/5$), by a half-turn (parallelograms), or,
with four distinct angles, by the two boundary components of one cylinder, which are homologous and so have equal length
(for instance $(2, 4, 5, 7)\pi/9$). For the parallelogram $(5, 2, 5, 2)\pi/7$ near the rhombus they occur exactly at the rational
side ratios $p/q$ with $|p - q| \leq 3$ (Proposition~\ref{prop:para}), so they accumulate there; at every ratio $p/q$ with $|p - q| \leq 3$
they occur.
(c) The rhombus is two copies of the Veech triangle $(1, 1, 3)\pi/5$ \cite{Vee89}, reflected in its long diagonal, and that
triangle has property $({\perp})$ by \cite[Theorems 4.3, 5.3]{Tri}. So $({\perp})$, unlike complete periodicity (Remark~\ref{rem:fold}),
does not pass to a polygon with a reflection tiling: a path that meets the fold line at a right angle meets no side of the
polygon there.
\end{remark}

\begin{proposition}[the parallelogram $(5, 2, 5, 2)\pi/7$]\label{prop:para}
Let $\Pi_\rho$ be the parallelogram with angles $(5, 2, 5, 2)\pi/7$, $|\sigma_1| = 1$ and $|\sigma_2| = \rho$. Put $\kappa = \sin(\pi/14)/\sin(5\pi/14)$
and $\delta = (1 - \kappa)/\kappa = 2\cos(\pi/7) + 2\cos(2\pi/7) = 3.0489\ldots$. If $\cos(2\pi/7) < \rho < 1/\cos(2\pi/7)$, then property
$({\perp})$ fails at $\Pi_\rho$ if and only if $\rho = p/q$ in lowest terms with $|p - q| < \delta$, that is $|p - q| \leq 3$. The free region
is then two cylinders exchanged by $\iota$. Their billiard paths are periodic with $2(p + q)$ segments, in the directions $5\pi/14$,
$15\pi/14$, $23\pi/14$ from $\sigma_1$ (or the reverse three). For every $\rho = p/q$ with $|p - q| \leq 3$, inside the window or not,
$({\perp})$ fails at $\Pi_\rho$.
\end{proposition}

\begin{proof}
Measure directions in units of $\pi/14$ from $\sigma_1$, so that $C$ is the fourteen odd $k$ (mod $28$). Reflection in $\sigma_1$ or $\sigma_3$
maps $k$ to $-k$, reflection in $\sigma_2$ or $\sigma_4$ maps $k$ to $20 - k$; a path in direction $7$ or $21$ meets $\sigma_1$ and $\sigma_3$ at
a right angle, one in direction $3$ or $17$ meets $\sigma_2$ and $\sigma_4$ at a right angle. Let $B = \{5, 15, 23\}$ (direction $5$
bisects the angle at $V_1$), $\bar B = B + 14$ and $O = \{11, 13, 25, 27\}$. The reflections map $B$ into $B \cup \{13, 25\}$ and $\bar B$
into $\bar B \cup O$. Write points as $V_1 + s u_1 + t u_2$ with $(s, t) \in [0, 1] \times [0, \rho]$, $u_i$ the unit direction of $\sigma_i$.
By the law of sines, a segment in direction $\varphi$ has $\Delta s/\Delta t = \sin(5\pi/7 - \varphi)/\sin\varphi$.

\emph{A free path stays in $B$ or in $\bar B$.} Let $\gamma$ be a regular path that meets no side at a right angle. A segment of $\gamma$
in direction $7$ cannot join $\sigma_2$ to $\sigma_4$, which needs $\Delta s = 1$ and $\Delta t = 1/\cos(2\pi/7) > \rho$; so it has an endpoint on
$\sigma_1$ or $\sigma_3$, where $\gamma$ meets that side at a right angle (forward or backward in time). Likewise a segment in direction $3$
cannot join $\sigma_1$ to $\sigma_3$ ($\Delta s = \rho/\cos(2\pi/7) > 1$), so it has an endpoint on $\sigma_2$ or $\sigma_4$, and $21$, $17$ are
the reverses of $7$, $3$. So $\gamma$ has no segment in these four directions. A segment in direction $13$ that ends (or starts) on
$\sigma_2$ or $\sigma_4$ is followed (or preceded) by one in direction $20 - 13 = 7$, and it cannot join $\sigma_1$ to $\sigma_3$, since
$|\Delta s| = \rho \sin(3\pi/14)/\sin(\pi/14) > 1$. A segment in direction $11$ that ends or starts on $\sigma_1$ or $\sigma_3$ is next to one
in direction $-11 = 17$, and it cannot join $\sigma_2$ to $\sigma_4$, since $\Delta t = \sin(3\pi/14)/\sin(\pi/14) > \rho$. Directions $25$ and
$27$ reverse $11$ and $13$. So $\gamma$ has no segment in $O$, and its directions lie all in $B$ or all in $\bar B$; reversing $\gamma$ if
needed, in $B$.

\emph{The rotation.} The reflection in the bisector at $V_1$ maps $\Pi_\rho$ onto a similar copy of $\Pi_{1/\rho}$, preserves $C$ and the
right-angle collisions, and $|p - q|$ is unchanged by $p/q \mapsto q/p$; so take $\rho \geq 1$. In the coordinates $(s, t)$ the
directions $5$, $15$, $23$ are $(1, 1)$, $(-1, -\kappa)$ and $(-\kappa, -1)$. Label a segment in direction $5$ by $\tau = t - s$. If
$\tau \leq \rho - 1$ it ends on $\sigma_2$ at $t = \tau + 1$, and the next segment, in direction $15$, reaches $\sigma_4$ at
$t = \tau + 1 - \kappa$, unless this is negative, when it meets $\sigma_1$ and $\gamma$ leaves $B$; the next label is $\tau + a$, with
$a = 1 - \kappa$. If $\tau > \rho - 1$ it ends on $\sigma_3$ at $s = \rho - \tau$, and the next segment, in direction $23$, reaches $\sigma_1$
at $s = \rho - \tau - \kappa\rho$, unless this is negative, when it meets $\sigma_4$ and $\gamma$ leaves $B$; the next label is
$\tau - \rho a$. As $-a \leq \rho - 1 \leq \rho a$ (this uses only $\kappa \leq \rho \leq 1/\kappa$), on $D = [-a, \rho a]$ this is the rotation by $a$ of the circle $D$, of length $(1 + \rho)a$, except on
$H = ((\rho - 1)a, \rho - 1]$, of length $(\rho - 1)\kappa$, whose paths leave $B$ at the next step; labels outside $D$ leave at once.
Directions in $B$ meet no side at a right angle, and the map on labels is injective, so the free paths in $B$ are the
bi-infinite orbits of this rotation, of rotation number $1/(1 + \rho)$, that miss $H$, less the two through vertices
($\tau \equiv \rho a$ and $\tau = \rho - 1$). At $\rho = 1$, $H$ is empty. At irrational $\rho$ every orbit is dense and $H$ is a non-empty
interval. At $\rho = p/q > 1$ the orbits are the cosets of $(a/q)\mathbb{Z}$, with $p + q$ points each, and some coset misses $H$ if and
only if $(p - q)\kappa/q < a/q$, that is $p - q < \delta$; the cosets that miss it form an interval of labels, of length the fraction
$1 - (p - q)/\delta$ of $D$. This interval is one cylinder of paths with $2(p + q)$ segments; it lifts to two cylinders of $F_\omega$
exchanged by $\iota$, and in the window all other leaves meet a vertical arc, so lie in $\cK$ (Lemma~\ref{lem:inv}). The rotation
argument did not use the window, only $\kappa \leq \rho \leq 1/\kappa$, and every $p/q$ with $|p - q| \leq 3$ lies in $[1/4, 4]$, inside
$[\kappa, 1/\kappa]$; this gives the last sentence.
\end{proof}

Outside the window of Proposition~\ref{prop:para} segments in direction $7$ can join $\sigma_2$ to $\sigma_4$, paths can leave $B$ and
return to it, and the first half of the proof does not apply: there the converse (a failure only at $p/q$ with $|p - q| \leq 3$) is proved
only at ratios computed (Table~\ref{tab:comp}, row 3).

\emph{Isolated failures.} Let $\Pi_t$ be a family of $k$-gons with fixed odd-$N$ angles and side lengths affine in $t$. Identify the surfaces $X_t$ by
their copies, as in the proof of Proposition~\ref{thm:B}. The \emph{change set} is the set of $t$ at which the set of realised words of
saddle connections of $F_\omega$ changes.

\begin{lemma}[flux]\label{lem:flux}
Suppose the free region of $X_{t^\ast}$ has area $A > 0$. Then there are $c, \varepsilon > 0$ such that, for $0 < |t - t^\ast| < \varepsilon$, the
points of $X_t$ whose forward $\omega$-orbit misses $\Fix(\iota)$ up to time $c/|t - t^\ast|$ have total area at least $A/2$. Hence:
\begin{enumerate}
\tightlist
\item[(i)] $X_t$ has a free region or an invariant cylinder of circumference at least $c/|t - t^\ast|$;
\item[(ii)] if $({\perp})$ holds for $0 < |t - t^\ast| < \varepsilon$, then $t^\ast$ is a limit of points of the change set from each side.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $W$ be the free region at $t^\ast$. Its frontier consists of swapped connections $e_1, \ldots, e_q$
(Lemma~\ref{lem:frontier}(a)), realised with strict inequalities. For $t$ near $t^\ast$ each word $e_j$ is still realised by a segment
$e_j(t)$ from vertex to vertex, whose holonomy $H_j(t)$ is affine in $t$ and parallel to $\omega$ at $t^\ast$. Its width transverse to
$\omega$ is at most $\kappa|t - t^\ast|$ for a constant $\kappa$. At $t^\ast$ the segments are disjoint away from their endpoints, and at a
common endpoint their germs make angles of at least $\pi$. Both conditions are open, so for $t$ near $t^\ast$ the segments stay
disjoint and keep their order along every side copy. The construction in the proof of Proposition~\ref{thm:B} then gives a
homeomorphism $\Phi_t\colon X_{t^\ast} \to X_t$ fixing every side copy setwise. The region $W_t = \Phi_t(W)$ is bounded by the $e_j(t)$, misses
$\Fix(\iota)$, and has area tending to $A$: it is a finite union of polygons cut from the copies by the chords, and their
vertices move continuously. A point of $W_t$ whose orbit reaches $\Fix(\iota)$ must first leave $W_t$ across some $e_j(t)$, and the flow
preserves area. The set of points crossing a segment of transverse width $\tau$ within time $T$ has area at most $T\tau$. So the
points of $W_t$ that leave within time $T$ have area at most $Tq\kappa|t - t^\ast|$. Take $T = A/(4q\kappa|t - t^\ast|)$. (If $\kappa = 0$
then $W$ persists and any $c$ works.)

(i) A point that stays off $\Fix(\iota)$ for time $T$ lies in a free region or in an invariant cylinder. The leaves of an invariant
cylinder cross $\Fix(\iota)$ twice per period, so in the second case the period exceeds $T$. (ii) By (i) and $({\perp})$, $X_t$ has an
invariant cylinder of circumference at least $c/|t - t^\ast|$. The number of cylinders is bounded in terms of the genus and the number of marked points \cite{Nav08}. On
an interval $(t^\ast, t^\ast + \delta)$ on which the realised words do not change, the cylinders keep their boundary connections, so
each circumference is an affine function of $t$ and is bounded. That contradicts (i).
\end{proof}

Part (ii) is used again in \S\ref{sec:7.2}, where a discrete change set rules out a free region (Theorem~\ref{thm:trap}).

Call $t^\ast$ an \emph{isolated failure} if $({\perp})$ fails at $t^\ast$ and holds on a punctured neighbourhood of $t^\ast$.

\begin{corollary}\label{cor:wall}
At an isolated failure there is a signed relation among the swapped-pair lengths, and $p \geq 2$. Every component of the
free region has a frontier connection that is realised at no other $t$ near $t^\ast$. And $t^\ast$ is a limit of the change set from
both sides.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:frontier} gives the relation, and a relation with one term would be a zero length. Near $t^\ast$ a frontier connection is realised at $t$ exactly when its direction equation holds there (its inequalities are strict at
$t^\ast$). The equation is affine in $t$ and holds at $t^\ast$, so either it holds identically, and the connection is realised on a
neighbourhood of $t^\ast$, or it holds at no other $t$. If for some component $W$ every frontier connection is of the first kind,
the openness step of the proof of Proposition~\ref{thm:B}, run on the line of the family, keeps $W$ free near $t^\ast$, which is a
contradiction. The
last statement is Lemma~\ref{lem:flux}(ii).
\end{proof}

So an isolated failure sits where a swapped connection that exists only at $t^\ast$ meets the other swapped connections of a
free frontier, with lengths satisfying a relation. The equality of lengths in the asymmetric examples of Remark~\ref{rem:01} needs no explanation of
its own, since the two boundary components of a cylinder both have length equal to its circumference. The real question is
whether all the connections of a free frontier can be realised on an interval of $t$, and that is the open case of
Proposition~\ref{thm:B} (\S\ref{sec:9}). The
lemma also explains what the computations show near $t^\ast$: escape times from the former free region grow like $1/|t - t^\ast|$,
and a coarse grid misses the free shapes because bisection lands on the changes that accumulate there.

\section{Complete periodicity fails at odd, including prime, $N$}\label{sec:6}

For a triangle with prime $N$ the perpendicular class has no swapped pair, so it is completely periodic
\cite[Theorem 4.3]{Tri}. In polygons this fails: by Proposition~\ref{thm:cert} a counterexample must have swapped pairs, and by
Proposition~\ref{thm:A} a signed relation among their lengths. We give an infinite family of quadrilaterals with no symmetry. Their failure
is not that of a triangle: not of the ear in which the proof runs (Remark~\ref{rem:ear}, by computation), nor of a triangle they fold
onto (Remark~\ref{rem:noFold}).

For $m \geq 1$ and $0 < x < \pi/(6m)$ let $S_1(m; x)$ be the quadrilateral $V_0V_1V_2V_3$ with angles
\[ \bigl(\pi - (3m + 1)x,\ 4mx,\ \pi - (m + 1)x,\ 2x\bigr) \]
at $V_0, \ldots, V_3$ and side lengths proportional to
\begin{align*} |V_0V_1| : |V_1V_2| &: |V_2V_3| : |V_3V_0| \\ &= 2\sin x\cos mx : 2\sin x\cos 3mx : \sin 4mx : \sin 4mx, \end{align*}
an isosceles apex at $V_3$. We place it with $V_0V_1$ along the positive real axis and its vertices counter-clockwise; directions are
complex numbers in this frame. (These close up: the diagonal $V_0V_2$ cuts off the isosceles triangle $V_2V_3V_0$, with
apex $2x$ and base $|V_0V_2| = 2\sin x\sin 4mx$, and the triangle $V_0V_1V_2$, with angles $\pi/2 - 3mx$, $4mx$, $\pi/2 - mx$, whose law of sines
gives the other two ratios.) At $x = a\pi/N$ with $N$ odd and $\gcd(a, N) = 1$ its angles are $(N - 3ma - a, 4ma, N - ma - a, 2a)\pi/N$, in
lowest terms. For $m = 1$, $a = 1$ this is $\Pi_N = (N - 4, 4, N - 2, 2)\pi/N$.

\begin{theorem}\label{thm:C}
Let $m \geq 1$ and $0 < x < \pi/(14m)$. In $S_1(m; x)$ there is an interval $J$ on the side $V_3V_0$ whose return map under the
billiard flow in direction $i\,e^{i(3m - 2)x}$ is the rotation by the fraction $4\sin^2(mx)$ of its length. Consequently, for every $a \geq 1$ and every odd
$N > 14ma$ with $\gcd(a, N) = 1$, the quadrilateral $S_1(m; a\pi/N)$, with angles
\[ (N - 3ma - a,\ 4ma,\ N - ma - a,\ 2a)\,\pi/N, \]
has a perpendicular class that is not completely periodic: the paths through $J$ fill a minimal component. It has four
distinct angles.
\end{theorem}

So for every odd $N \geq 15$ --- in particular every prime $N \geq 17$ --- there are convex quadrilaterals with denominator $N$ and no
symmetry whose perpendicular class is not completely periodic; for $N \geq 29$ there are several (one for each
$(m, a)$ with $14ma < N$ and $\gcd(a, N) = 1$). The parameter $m$ enters only through $\theta = mx$ and the apex $2x$: the construction is
the ear $V_0V_1V_2$, with angles $\pi/2 - 3\theta$, $4\theta$, $\pi/2 - \theta$, and an isosceles triangle of apex $2\theta/m$ on its long side, and $m$ is half the
number of reflections in that triangle during a passage at angle $2\theta$ (Lemma~\ref{lem:mirror}). Remark~\ref{rem:design} says how the family
was found and why it works.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig2.pdf}
\caption{$S_1(1; \pi/17) = \Pi_{17} = (13, 4, 15, 2)\pi/17$, to scale (Theorem~\ref{thm:C}). (a) The interval $J = J_0 \cup J_1$ on
$\sigma_3$, with one leaf from $J_0$ (blue, solid) and one from $J_1$ (orange, dashed); the strips of the torus are the bands of such leaves. (b) The bands from $J_0$ and $J_1$ unfolded along the $24$ letters of
$W_0$ (top) and the $18$ of $W_1$ (bottom), with the flow horizontal, from the same start copy (shaded, left). The fans are runs of
copies about images of the apex $V_3$. Each band ends on $\sigma_3$ in a translate of the start copy (shaded, right): $J_0$ returns to $J$ shifted by $|J_1|$, and $J_1$ onto
the first $|J_1|$ of $J$. The dots are the vertices that pin the ends of $J_0$ and $J_1$. The band from $J_1$ (dotted) is thin because $|J_1|/|J| = 4\sin^2(\pi/17) \approx 0.135$.}\label{fig:s1}
\end{figure}

\begin{proof}[Proof of the consequence]
At $x = a\pi/N$ the direction $i\,e^{i(3m - 2)x}$ is $i\,e^{ij\pi/N} = e^{i(N + 2j)\pi/2N}$ with $j = (3m - 2)a$, an odd multiple of $\pi/2N$ since $N$ is
odd, so it lies in the perpendicular class. The rotation number $4\sin^2(ma\pi/N) = 2 - 2\cos(2ma\pi/N)$
is irrational: $r = ma/N$ has reduced denominator $N/\gcd(m, N)$ (as $\gcd(a, N) = 1$), which is at least $N/m > 14a \geq 14$, and $2\cos(2\pi r)$ is rational for rational $r$ only
when the denominator of $r$ is $1, 2, 3, 4$ or $6$ \cite[Ch.~3]{Niv56}. A point of $J$ off the countably many separatrices therefore has a
non-periodic orbit that meets no vertex, and the class is not completely periodic. On the unfolding, the union of the regular
leaves through a lift of $J$ is open and invariant, and each of its leaves is dense in it, since the return map to $J$ is an
irrational rotation; so it is a minimal component. The angles are distinct for $N > 14ma$.
\end{proof}

\begin{proof}[Proof of the return map]
Write $\theta = mx$, so $0 < \theta < \pi/14$. The diagonal $V_0V_2$ cuts $S_1(m; x)$ into the \emph{ear} $E = V_0V_1V_2$, with angles $\pi/2 - 3\theta$,
$4\theta$, $\pi/2 - \theta$ at $V_0, V_1, V_2$, and the isosceles triangle $\Delta = V_2V_3V_0$ with apex $2x$ (Figure~\ref{fig:ear}(a)). Scale so that
$|V_0V_2| = 1$, and give a point of $V_0V_2$ by its distance from $V_0$. A billiard path crossing the diagonal is either in $E$, where
it reflects in $\sigma_0$ and $\sigma_1$, or in $\Delta$, where it reflects in $\sigma_2$ and $\sigma_3$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_ear.pdf}
\caption{The proof of Theorem~\ref{thm:C}, for $m = 1$, $x = 0.2$. (a) The diagonal $V_0V_2$ cuts $S_1(m; x)$ into the ear $E$ (blue) and
the isosceles triangle $\Delta$ (beige). (b) Lemma~\ref{lem:mirror} with $n = 4$: the copies of $\Delta$ about $V_3$ form a fan with outer edges
$e_0, \ldots, e_4$. A path entering at angle $4x$ is a chord symmetric about the axis $\ell$, and it leaves $e_4$ at the mirror point. The ears
on $e_0$ and $e_4$ are drawn; refolded, both are $E$.}\label{fig:ear}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_visits.pdf}
\caption{The visits of the proof of Theorem~\ref{thm:C} in the ear $E$, traced at $\theta = 0.15$ with $V_0V_2$ horizontal. Colours by visit: first
($\sigma_0\sigma_1$) blue, second ($\sigma_0$) red, third ($\sigma_1\sigma_0$) green, fourth ($\sigma_1\sigma_0\sigma_1$) purple. Dots are entries into $E$, labelled by
state; dotted arcs are passages across $\Delta$, which return a path at the mirror point (Lemma~\ref{lem:mirror}). (a) A path from $[h_0, h_1)$
makes the first, second and fourth visits and returns at $u - h_0$. (b) A path from $[0, h_0)$ makes the third visit as well, the loop from
$S_4$ to $S_4$, and returns at $u + h_1 - h_0$.}\label{fig:visits}
\end{figure}

\begin{lemma}[the mirror base]\label{lem:mirror}
Let $n \geq 2$ be even with $(n + 1)x < \pi/2$. A billiard path that enters $\Delta$ through $V_0V_2$ at the point $u$, at angle $nx$ to
$V_0V_2$, reflects $n$ times, alternately in $\sigma_2$ and $\sigma_3$, and leaves $\Delta$ through $V_0V_2$ at the point $1 - u$, again at angle $nx$ to
$V_0V_2$ and with its velocity's component along $V_0V_2$ of the same sign. It meets no vertex.
\end{lemma}

\begin{proof}
Unfold $\Delta$ along the path, reflecting in $\sigma_2$ and $\sigma_3$: the copies $\Delta_0 = \Delta, \Delta_1, \ldots$ fan out about $V_3$, each with apex $2x$, and the
outer edge $e_j$ of $\Delta_j$ is a copy of $V_0V_2$ (Figure~\ref{fig:ear}(b)). As $2(n + 1)x < \pi$, the union $P$ of $\Delta_0, \ldots, \Delta_n$ is a convex polygon
with vertex $V_3$. The directions of $e_0$ and $e_n$ differ by $2nx$, so a line meeting $e_0$ at angle $nx$ meets the line of $e_n$ at angle $nx$:
it is perpendicular to the axis $\ell$ of $P$ through $V_3$, and the reflection $R$ in $\ell$, which maps $P$ onto itself and $e_0$ onto $e_n$, maps the
line onto itself. So the line meets $e_n$ at $R$ of its point on $e_0$. A segment joining interior points of two edges of a convex polygon
meets the boundary only at its ends, so the path crosses the radii between $e_0$ and $e_n$ at interior points and leaves $P$ through $e_n$.
The copies $\Delta_j$ with $j$ even are images of $\Delta$ under rotations about $V_3$, with the labels of the vertices kept; $R$ reverses
orientation and maps $\Delta_0$ onto $\Delta_n$, so it takes the end of $e_0$ over $V_0$ to the end of $e_n$ over $V_2$. Refolding, by the rotation
taking $\Delta_n$ to $\Delta$, the exit point is at distance $u$ from $V_2$. Finally $R$ reverses the path's direction and maps the direction of
$e_0$ (from $V_0$ to $V_2$) to minus that of $e_n$, which gives the same sign of the tangential component; the rotation preserves it.
\end{proof}

\emph{The states.} The angles $2\theta, 4\theta, 6\theta$ are $nx$ with $n = 2m, 4m, 6m$ even, and $(6m + 1)x \leq 7\theta < \pi/2$, so the lemma applies
to them. So in these directions the flow reduces to $E$: each passage across $\Delta$ returns the path to $V_0V_2$ at the mirror
point, at the same angle and in the same sense. Consider three \emph{states} of a path entering $E$ through $V_0V_2$: $S_6$, at
angle $6\theta$, moving towards $V_0$; $S_2$, at angle $2\theta$, towards $V_0$; and $S_4$, at angle $4\theta$, towards $V_2$. Measure the direction of
a path in $E$ by its angle $\varphi \in (0, \pi)$ from the ray $V_0V_2$. The side $\sigma_0$ makes the angle $\pi/2 - 3\theta$ with $V_0V_2$ at $V_0$, and $\sigma_1$
the angle $\pi/2 - \theta$ at $V_2$, so reflection in them is
\[ \varphi \mapsto \pi - 6\theta - \varphi \quad (\sigma_0), \qquad \varphi \mapsto \pi + 2\theta - \varphi \quad (\sigma_1). \]
Four \emph{visits} to $E$ connect the states, and each is followed by the mirror base (Figure~\ref{fig:visits}):
\begin{align*}
\text{first visit}\quad &S_6 \xrightarrow{\ \sigma_0\sigma_1\ } S_2: && u \mapsto u\,\frac{\sin 6\theta}{\sin 2\theta},\\
\text{second visit}\quad &S_2 \xrightarrow{\ \sigma_0\ } S_4: && v \mapsto 1 - \frac{v}{2\cos 2\theta},\\
\text{third visit}\quad &S_4 \xrightarrow{\ \sigma_1\sigma_0\ } S_4: && w \mapsto w - \frac{1}{2\cos 2\theta},\\
\text{fourth visit}\quad &S_4 \xrightarrow{\ \sigma_1\sigma_0\sigma_1\ } S_6: && w \mapsto \Bigl(\frac{1}{2\cos 2\theta} - w\Bigr)\frac{\sin 4\theta}{\sin 6\theta}.
\end{align*}
The angles follow from the two reflection formulas. The positions follow from the law of sines in the triangles that each
segment cuts off at a vertex, together with $\cos^2\theta - \cos^2 3\theta = \sin 2\theta\sin 4\theta$. In detail:
\begin{itemize}
\item \emph{First visit.} From $S_6$ at $u$ the path meets $\sigma_0$ at distance $2u\sin 3\theta$ from $V_0$ (the triangle it cuts off is isosceles), runs
parallel to $V_0V_2$ at height $h = u\sin 6\theta$, meets $\sigma_1$ at distance $h/\cos\theta$ from $V_2$, and returns to $V_0V_2$ at $1 - h(\tan\theta + \cot 2\theta)
= 1 - h/\sin 2\theta$.
\item \emph{Second visit.} From $S_2$ at $v$ the path meets $\sigma_0$ and leaves at $v\sin 2\theta/\sin 4\theta$.
\item \emph{Third and fourth visits.} From $S_4$ at $w$, with $b = 1 - w$, the path meets $\sigma_1$ at distance $b\sin 4\theta/\cos 3\theta$ from $V_2$, then $\sigma_0$ at
distance $(\sin 2\theta + b\sin 4\theta)/\cos\theta$ from $V_0$, and then heads down at angle $4\theta$. It reaches $V_0V_2$ at $1/(2\cos 2\theta) + b$ if this is
less than $1$, that is, if $w > 1/(2\cos 2\theta)$ (the third visit). Otherwise it first meets $\sigma_1$, at distance $e\sin 4\theta/\cos 5\theta$ from $V_2$,
where $e = 1/(2\cos 2\theta) - w$, and leaves at distance $e\sin 4\theta/\sin 6\theta$ from $V_2$ at angle $6\theta$ towards $V_0$ (the fourth visit).
\end{itemize}

\emph{The return map.} Let $J' = [0, h_1) \subset V_0V_2$ in state $S_6$, with $h_1 = \sin 2\theta/\sin 6\theta$, cut at $h_0 = (2\cos 2\theta - 1)\sin 2\theta/\sin 6\theta
= 1/(1 + 2\cos 2\theta)$. From $u \in J'$ the first two visits lead to $S_4$ at $w = 1 - u\sin 6\theta/\sin 4\theta$. If $u > h_0$ then $w < 1/(2\cos 2\theta)$,
the fourth visit follows, and the path returns to $S_6$ at $u - h_0$. If $u < h_0$, the third visit leads to $w' = w - 1/(2\cos 2\theta) <
1 - 1/(2\cos 2\theta) \leq 1/(2\cos 2\theta)$, so the fourth visit follows, and the path returns to $S_6$ at
\[ \Bigl(\frac1{\cos 2\theta} - 1 + u\,\frac{\sin 6\theta}{\sin 4\theta}\Bigr)\frac{\sin 4\theta}{\sin 6\theta} = u + 4\sin^2\theta\,\frac{\sin 2\theta}{\sin 6\theta} = u + 4\sin^2\theta\,h_1. \]
So the return map of $J'$ exchanges $[0, h_0)$ and $[h_0, h_1)$. It is the rotation of $J'$, viewed as a circle, by the fraction $4\sin^2\theta$ of
its length; $h_1 - h_0 = 4\sin^2\theta\,h_1$. The third visit occurs at most once, which is why there are exactly two return words.

\emph{Realisability.} The ear is convex, so a segment from a point of its boundary into $E$ leaves it at exactly one point. So the
visits are as described as soon as each hit point found above lies inside its side. Each hit point is affine in the starting
point, so it suffices to check the ends of the ranges. Here $u \in (0, h_1)$, $v \in (0, 1)$, and every entry into $S_4$ has $w \in (0, 1)$.
\begin{enumerate}
\tightlist
\item[(C1)] The first hit on $\sigma_0$ is below $V_1$: $2h_1\sin 3\theta < |V_0V_1| = \cos\theta/\sin 4\theta$, that is $\sin 2\theta\sin 4\theta < \cos\theta\cos 3\theta$, or
$\cos 4\theta + \cos 6\theta > 0$. This holds as $\theta < \pi/10$. The hit on $\sigma_1$ is below $V_1$ by the same inequality.
\item[(C2)] The first visit returns inside $V_0V_2$: $u\sin 6\theta/\sin 2\theta < 1$, which is $u < h_1$.
\item[(C3)] The second visit: $v/(2\cos 2\theta) < \cos\theta/\sin 4\theta$ for $v < 1$, that is $\sin 2\theta < \cos\theta$; it returns at $v/(2\cos 2\theta) < 1$.
\item[(C4)] The hit on $\sigma_1$ from $S_4$ is below $V_1$: $a\sin 4\theta/\cos 3\theta < |V_2V_1| = \cos 3\theta/\sin 4\theta$ for all $b \in (0, 1)$, that is $\sin 4\theta
\leq \cos 3\theta$, or $\theta \leq \pi/14$. The hit on $\sigma_0$ that follows is then automatic: its distance from $V_1$ is that of the hit on $\sigma_1$
times $\cos 3\theta/\cos\theta$.
\item[(C5)] In the fourth visit the second hit on $\sigma_1$ is below $V_1$: for $e < 1/(2\cos 2\theta)$ this needs
$e\sin 4\theta/\cos 5\theta < \cos 3\theta/\sin 4\theta$, that is
$\sin^2 4\theta < 2\cos 2\theta\cos 3\theta\cos 5\theta$. Indeed
\begin{align*} 2\cos 2\theta\cos 3\theta\cos 5\theta - \sin^2 4\theta &= \tfrac12(\cos 4\theta + \cos 6\theta + \cos 8\theta + \cos 10\theta)\\ &= \frac{\sin 4\theta\cos 7\theta}{2\sin\theta} > 0. \end{align*}
\item[(C6)] The fourth visit returns inside $V_0V_2$: $e\sin 4\theta/\sin 6\theta < h_1 < 1$.
\end{enumerate}
Both (C4) and (C5) become equalities at $\theta = \pi/14$ and $w = 0$, the limit of the second entry into $S_4$ as $u \to h_0$. There the
direction $4\theta$ of $S_4$ is parallel to $\sigma_0$, and the path from $V_0$ in state $S_4$ runs into $V_1$. At $m = 1$ the bound is also the
hypothesis $(6m + 1)x < \pi/2$ of Lemma~\ref{lem:mirror} for the passage at $6\theta$; for $m \geq 2$ that hypothesis is weaker, and (C4), (C5) alone bind.

\emph{The section on $\sigma_3$.} A path entering $E$ in state $S_6$ has just crossed $\Delta$ in a flight of $6m$ reflections (Lemma~\ref{lem:mirror}).
The first of them is in $\sigma_3$, with outgoing direction $d = i\,e^{i(3m - 2)x}$ in the frame fixed above. So the flow carries an
interval $J$ of $\sigma_3$, in direction $d$, affinely onto $J'$.
Along a cycle, the other reflections in $\sigma_3$ have outgoing directions that differ from $d$ by $4\theta + 4qx$, $2\theta + (4q + 2)x$ or $4qx$, with
$q \geq 0$ in the flights at angles $2\theta$ and $4\theta$ and $q \geq 1$ in the flight at angle $6\theta$. All of these lie in $(0, \pi)$, so the first return to $J$ in
direction $d$ is the return to $J'$ found above. Let $J_0, J_1 \subset J$ be the images of $[0, h_0)$ and $[h_0, h_1)$. Recording the sides met (writing $i$ for $\sigma_i$), a path from $J_0$ follows
\[ W_0 = (23)^{3m-1}2\cdot 013\cdot(23)^{m-1}2\cdot 02\cdot(32)^{2m-1}3\cdot 102\cdot(32)^{2m-1}3\cdot 1013 \]
back to $J$, and a path from $J_1$ follows $W_1$, which is $W_0$ with the factor $102\cdot(32)^{2m-1}3$ deleted (Figure~\ref{fig:s1}). Their maximal runs of the
letters $2, 3$ are the flights, of $2m$, $4m$, $4m$ and $6m$ reflections (the last split as $6m - 1$ at the start and $1$ at the end), and their runs
of the letters $0, 1$ are the visits $\sigma_0\sigma_1$, $\sigma_0$, $\sigma_1\sigma_0$ (in $W_0$ only), $\sigma_1\sigma_0\sigma_1$. The widths are $|J_i| = \delta_i/(2\cos((6m - 1)x))$ in the units of the theorem, with
\begin{align*} \delta_0 &= 4\sin x\,\sin 2mx\,\sin 4mx\,(2\cos 2mx - 1),\\ \delta_1 &= 16\sin x\,\sin^2 mx\,\sin 2mx\,\sin 4mx, \end{align*}
so that $\delta_0/2$ and $\delta_1/2$, the widths of the two bands transverse to their direction, are $h_0$ and $h_1 - h_0$ times
$|V_0V_2|\sin 6\theta = 2\sin x\sin 4\theta\sin 6\theta$.
\end{proof}

An exact computation in the single variable $e^{i\theta}$ confirms the return map and all the hit points (Appendix~\ref{app:B}, A.1).

\begin{remark}[where the family comes from]\label{rem:design}
The family was found by computer. A census of quadrilaterals that a diagonal cuts into a triangle and an isosceles triangle turned up
$\Pi_{15}$ and $\Pi_{17}$. The exact flow decomposition (Appendix~\ref{app:B}, A.2) showed a two-interval exchange in each, with the same two
return words, of $24$ and $18$ letters, at every $N$ measured, and a larger census gave the series $S_1(m)$. The proof above explains it
afterwards, in two points.

\emph{Two words.} The visit $\sigma_1\sigma_0$ is the rotation by $-8\theta$ about $V_1$, which takes the entering direction $4\theta$ of $S_4$ to the exit
direction $-4\theta$. So $S_4$ is its fixed state, and a loop $S_4 \to S_4$ can be inserted in the cycle or left out (Figure~\ref{fig:visits}). It occurs at most once,
since the third visit lands below $1/(2\cos 2\theta)$.

\emph{The fraction.} Let $\rho$ be the distance from $V_1$ to the line of a path. Reflections in $\sigma_0$ and $\sigma_1$, lines through $V_1$, keep $\rho$.
By Lemma~\ref{lem:mirror} a passage across $\Delta$ replaces the line by its image under the reflection in the perpendicular bisector of $V_0V_2$,
so it changes $\rho$ by $\pm|V_1V_1'|\sin\alpha$, where $\alpha$ is the angle of the passage, $V_1'$ is the mirror image of $V_1$ and $|V_1V_1'| = 1/(2\cos 2\theta)$;
the sign is $+$ for a passage made moving towards $V_0$ and $-$ for one towards $V_2$. A path from $[h_0, h_1)$ passes at $2\theta$, $4\theta$, $6\theta$, so $\rho$
grows by $(\sin 2\theta - \sin 4\theta + \sin 6\theta)/(2\cos 2\theta) = h_0\sin 6\theta$. A path from $[0, h_0)$ makes one more passage at $4\theta$, which subtracts
$\sin 4\theta/(2\cos 2\theta) = h_1\sin 6\theta$. On $J'$, $\rho$ decreases at the rate $\sin 6\theta$ in $u$, so the two pieces move by $-h_0$ and $h_1 - h_0$, and the
fraction is $1 - h_0/h_1 = 2 - 2\cos 2\theta = 4\sin^2\theta$.
\end{remark}

\begin{remark}[the ear]\label{rem:ear}
At $x = a\pi/N$ the ear $E$ has angles $(N - 6ma, 8ma, N - 2ma)\pi/2N$, a triangle of even denominator $2N$ when $\gcd(m, N) = 1$. One may
ask whether the failure in Theorem~\ref{thm:C} is inherited from it, as the failures of Remark~\ref{rem:fold} are inherited from a
triangle. It is not. The proof does not use the billiard in $E$, in which the side $V_0V_2$ is a mirror and returns a path at the
point where it arrived; the passage across $\Delta$ returns it at the mirror point. Nor is that passage a gluing of $E$ to itself:
an isometric gluing of $V_0V_2$ to itself by $u \mapsto 1 - u$ reverses the side, and with it the velocity's component along the side, which
the passage keeps (Lemma~\ref{lem:mirror}). So ``the ear with its mirror base'' is not a flat surface; it describes the flow only in the
finitely many directions of the class. Finally, the billiard in $E$ is completely periodic in the direction $i\,e^{i(3m - 2)x}$ at every point
computed, while $S_1(m; a\pi/N)$ is not (Table~\ref{tab:comp}, row 4). The minimal component is created by the isosceles half.
\end{remark}

\begin{remark}[no reflection tiling]\label{rem:noFold}
A \emph{reflection tiling} of a polygon $\Pi$ by a triangle $T$ is a tiling by congruent copies of $T$ in which every interior edge is a
mirror between its two tiles. The quadrilaterals of Theorem~\ref{thm:C} have none: for $m, a \geq 1$, $N$ odd, $\gcd(a, N) = 1$ and $N > 14ma$,
the quadrilateral $Q = (N - 3ma - a, 4ma, N - ma - a, 2a)\pi/N$ has no reflection tiling by a triangle. So the route of Remark~\ref{rem:fold}, by
which the known examples inherit a failure from a triangle, is closed for them as well.
\end{remark}

\begin{proof}[Proof of the claim in Remark~\ref{rem:noFold}]
Measure angles in units of $\pi/N$. In a reflection tiling by $T$, with angles $(t_1, t_2, t_3)$, $t_1 + t_2 + t_3 = N$ (real, positive), the
tiling is edge to edge and two tiles sharing an edge are mirror images. So all the tiles at a vertex point $P$ have the same vertex
of $T$ there, its \emph{label}, with angle $t$, and: if $P$ is a corner of $Q$ with angle $A$, then $A = kt$; if $P$ is a boundary point
that is not a corner, $N = kt$; if $P$ is interior, $2N = kt$ with $k$ even. In the last two cases $t = N/k$ with an integer
$k \geq 2$. Every label occurs at some vertex point.

\emph{A label at only one corner.} Suppose the label at a corner $P$ occurs at no other vertex point. Then every tile has a vertex at
$P$, so $Q$ is a fan of $k \geq 2$ tiles around $P$, with outer points $P_0, \ldots, P_k$. Consecutive tiles are mirror images, so the angles
at $P_1, \ldots, P_{k-1}$ are alternately $2\gamma$ and $2\beta$, and the end angles are $\beta$ at $P_0$ and $\beta$ or $\gamma$ at $P_k$. Since $N$ is odd, no corner
has angle $N/2$. If no inner point is flat then $k = 2$ (four corners), and $P_0$, $P_2$ have the same angle. If some inner point is
flat then $2\beta = N$ or $2\gamma = N$, and the end angles cannot be $N/2$, so $\gamma = N/2$, the inner angles alternate flat and $2\beta$, and
exactly one inner point is non-flat; then $k = 3$, which puts the angle $\gamma = N/2$ at $P_3$, or $k = 4$, and $P_0$, $P_4$ both have angle $\beta$. In the cases $k = 2$ and $k = 4$, $Q$ has two equal angles, but its four angles are distinct for $N > 14ma$. So every label occurs at a second vertex point.

\emph{Bounding the labels at two corners.} Let $\Gamma = N - (m+1)a$ and $\Gamma' = N - (3m+1)a$ (the angles at $V_2$, $V_0$), with labels $t$ and $t'$. The label $t$ occurs at a
second vertex point, so $\Gamma/t$ and $Y/t$ are integers for some $Y \in \{N, 4ma, 2a, \Gamma'\}$, and hence $t$ divides $g = \gcd(\Gamma, Y)$ in the sense
that $g/t$ is an integer. Here $\gcd(\Gamma, N) = \gcd(m + 1, N) \leq m + 1$, $\gcd(\Gamma, 4ma) \leq 4ma$, $\gcd(\Gamma, 2a) \leq 2a$ and
$\gcd(\Gamma, \Gamma') = \gcd(\Gamma, 2ma) \leq 2ma$. So $t \leq 4ma$, and if $t > 3ma$ then $t = \gcd(\Gamma, 4ma) = 4ma$, the only divisor of $4ma$ greater than
$2ma$. In the same way $t' \leq 4ma$ (now $\gcd(\Gamma', N) = \gcd(3m + 1, N)$), and if $t' > 3ma$ then $t' = 4ma$, or $a = 1$ and $t' = 3m + 1$.

\emph{Different labels at $\Gamma$ and $\Gamma'$.} The third label has angle $s = N - t - t' \geq N - 8ma > 6ma$. It cannot sit at the corners
$4ma$ or $2a$, nor at $\Gamma$ or $\Gamma'$, so $s = N/k$ with $k \geq 2$. Then $t + t' = N - s \geq N/2 > 7ma$, so $t, t' > 3ma$. By the bounds,
$t + t' = 8ma$, or $a = 1$ and $t + t' = 7m + 1$. In both cases $N(1 - 1/k) = t + t'$. For $k = 2$ this makes $N$ even, and for $k \geq 3$ it gives
$N \leq \tfrac32(t + t') \leq 12ma$. Both are impossible.

\emph{The same label at $\Gamma$ and $\Gamma'$.} Then $\Gamma/t$ and $\Gamma'/t$ are integers, so $(\Gamma - \Gamma')/t = 2ma/t$ is an integer and $t \leq 2ma$. The
other two labels have angles $v + w = N - t \geq N - 2ma > 12ma$. If both sit at non-corner points then $1/k_1 + 1/k_2 = 1 - t/N$ lies
in $(6/7, 1)$, and no integers $k_1, k_2 \geq 2$ do that ($1/2 + 1/2 = 1$, and otherwise the sum is at most $1/2 + 1/3$). If one sits at a
corner other than $\Gamma$, $\Gamma'$, its angle is at most $4ma$, and the other is at most $\max(4ma, N/2)$, so $v + w \leq 4ma + N/2 < N - 2ma$. Both
give a contradiction.
\end{proof}

Remarks~\ref{rem:ear} and~\ref{rem:noFold} do not exclude every route: we do not decide whether $S_1(m; x)$ has a reflection tiling by a polygon that is not a triangle, or whether
its unfolding covers a translation surface of smaller genus.

\begin{remark}[the chord run]\label{rem:onset}
For $6ma < N < 14ma$ the template of Theorem~\ref{thm:C} is gone, and the length criterion can give complete periodicity instead. Let the
\emph{run} be the parallel chords $2r\sin(jx)$, $j$ odd, $jx < \pi/2$, across the fan of copies around the apex $V_3$ ($r = |V_3V_0|$), and $p_{\mathrm{run}}$
their number. The run's lengths are $\mathbb{Q}$-linearly independent if and only if $p_{\mathrm{run}} \leq d_N = |(\mathbb{Z}/N\mathbb{Z})^\times|/2$. Indeed $\sin jx = \pm c\,f_j(c^2)$ with $c = \sin x$,
$f_j$ a polynomial of degree $(j - 1)/2$, so the run spans $c\cdot\mathbb{Q}[s]_{\leq p_{\mathrm{run}} - 1}$ with $s = \sin^2 x = (1 - \cos 2x)/2$, and
$[\mathbb{Q}(s) : \mathbb{Q}] = d_N$ since $\gcd(2a, N) = 1$ \cite{Leh33}. So if the swapped pairs of $S_1(m; a\pi/N)$ are exactly the run and $p_{\mathrm{run}} \leq d_N$,
Proposition~\ref{thm:A} gives complete periodicity. Problem~2 asks whether this is what happens.
\end{remark}

\begin{remark}[folding]\label{rem:fold}
If $\Pi$ has a reflection tiling by a triangle $T$, folding each tile onto $T$ maps the billiard flow of $\Pi$ onto that of $T$, and a
direction of $\Pi$ is completely periodic if and only if the direction of $T$ it folds onto is. This gives cheaper counterexamples, but
they inherit the failure from a triangle, of even denominator. For instance the convex kite $(119, 45, 45, 45)\pi/127$, of prime
denominator, is doubled from $(45, 90, 119)\pi/254$, whose class containing the normals of the two sides at the vertex with angle $90\pi/254$ is not completely
periodic (Table~\ref{tab:comp}, row 6). Few such examples are known, since a parent must satisfy parity constraints on its fans of tiles. Theorem~\ref{thm:C}
gives every odd $N \geq 15$, polygons with no symmetry, and a proof that rests on no census.
\end{remark}

\section{Property $({\perp})$ at every side length}\label{sec:7}

By Proposition~\ref{thm:B}, for fixed angles $({\perp})$ either holds at almost every side length or fails on an open set. Here are
two settings in which it holds at every small cut of a given polygon, or at every side length outright: small
corner cuts of a polygon with $({\perp})$ (\S\ref{sec:7.1}), and trapezoids whose caps return rays to the strip only boundedly
often (\S\ref{sec:7.2}). The \emph{stopped prong} of a slot is its prong cut off at its first right-angle collision, beyond which
the path retraces itself; its \emph{end} is a vertex, a right angle, or none. In \S\ref{sec:7.2} every prong is stopped, and there
we write prong for stopped prong.

\subsection{Corner cuts}\label{sec:7.1}

Let $T$ be a polygon with angles $\pi a_i/N$, $N$ odd, $\gcd(a_1, \ldots, a_k, N) = 1$, and $V$ a vertex of $T$ with angle $a\pi/N$. For
integers $\beta, \gamma \geq 1$ with $\beta + \gamma = N - a$, let $\Pi_s$ be $T$ with the triangle $VPR$ cut off, where $P, R$ lie on the
two sides at $V$, the triangle has angles $(a, \beta, \gamma)\pi/N$ at $(V, P, R)$, and $|VP| = s\sin(\gamma\pi/N)$, $|VR| = s\sin(\beta\pi/N)$. Then $\Pi_s$ is
rational with the same $N$, and the gcd of its angles and $N$ is still $1$: a common divisor divides $\beta$ and $\gamma$, hence $a$, hence
the gcd for $T$. So $\Pi_s$ has the same perpendicular class $C$ as $T$.

\begin{lemma}[small cuts are scale-free]\label{lem:K}
Suppose every prong of $T$ reaches a vertex, i.e.\ $T$ is completely periodic (Proposition~\ref{thm:cert}). Then there is $s_0 > 0$ such
that for $0 < s < s_0$:
\begin{enumerate}
\tightlist
\item[(i)] the stopped prong of each slot of $\Pi_s$ has the same itinerary for all $s$: the same type of end (vertex, right
  angle, or none), the same end, and the same sequence of sides;
\item[(ii)] so $p(\Pi_s)$ and $s'(\Pi_s)$ are constant, the swapped pairs are given by the same words, and their lengths are affine
  in $s$;
\item[(iii)] unless a signed relation among the swapped-pair lengths holds identically in $s$, $({\perp})$ fails for at most
  $(3^p - 1)/2$ values of $s \in (0, s_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $\rho > 0$ less than half the least distance between vertices of $T$ and less than the distance from $V$ to the sides of
$T$ not at $V$. Then $\Pi_s \cap B(V, \rho) = s\cdot(\Lambda \cap B(0, \rho/s))$ (Figure~\ref{fig:cut}(a)), where $\Lambda$ is the wedge of angle $a\pi/N$ with the triangle $VPR$ at $s = 1$
removed, independent of $s$. The \emph{offset} of a segment from a point is its distance from the point measured
perpendicular to the segment. Let $\delta > 0$ be less than the distance from each prong of $T$ to every vertex of $T$, apart
from the first and last segments of the prong inside the $\rho$-balls around its end vertices.

(1) \emph{The local model.} Let $e$ be the unit bisector of the angle at $V$. The inward normals $n$ of the three sides of $\Lambda$ satisfy
$n \cdot e > 0$, and no direction of $C$ is a side direction. So each reflection in a side of $\Lambda$ raises $v \cdot e$ ($v$ the unit
velocity) by at least a constant $c > 0$, and a ray leaves $\Lambda$ after at most $\lfloor 2/c\rfloor$ reflections, with exit direction strictly
inside the angle at $V$. Along each of the finitely many reflection patterns the line of the $j$th segment is at distance
$\pm x + \text{const}$ from $P$ and from $R$, where $x$ is the entry offset. So the set $\mathcal{E}$ of entry offsets at which the ray reaches $P$ or $R$ is
finite and independent of $s$. Off $\mathcal{E}$, a ray entering along a prong of $V$ at offset $x$ either meets a side of $\Lambda$ at a right
angle or leaves along a prong of another slot $(V, u)$ at an offset $f(x)$; $f$ is a piecewise isometry, again independent of $s$.

(2) \emph{Offsets stay small.} Let $M = \max(\sin(\beta\pi/N), \sin(\gamma\pi/N)) \leq 1$, so that $|VP|, |VR| \leq Ms$. A reflection in a side at $V$
keeps the distance from $V$ to the line; after a reflection in $PR$ the line passes through a point of $PR$, so its offset from $V$
is at most $Ms$; prongs from $P$ and $R$ start at offset at most $Ms$; and the transitions in (3) keep the offset. So every
itinerary, finite or not, has offsets at most $Ms$.

(3) \emph{Passing a vertex $V' \neq V$.} A segment arriving at offset $xs$ along a prong of $T$ that ends at $V'$ turns half-way round the
cone point over $V'$ at distance $|x|s$, on the side given by the sign of $x$. Either it hits $V'$ ($x = 0$); or the half-turn contains a
vertical arc issuing from $V'$, which the segment meets at a right angle at distance $|x|s$ from $V'$; or it leaves along the prong of
$T$ from $V'$ on that side, at the same offset $xs$ (a line passing a cone point at distance $d$ is at distance $d$ from both
separatrices bounding the developed half-plane). The outcome does not depend on $s$.

(4) \emph{Itineraries.} A stopped prong of $\Pi_s$ from $P$ or $R$ starts in the local model, and one from a vertex $V' \neq V$ follows the prong of $T$
from $V'$ at offset $0$. By (1)--(3), every stopped prong of $\Pi_s$ follows an itinerary independent of $s$: prongs of $T$ joined by
passages of vertices, ending at a right-angle collision, at a vertex ($x = 0$ at $V' \neq V$, or $x \in \mathcal{E}$ at $V$), or never. This
description is correct as long as each segment stays within $Ms$ of its prong of $T$, misses the cut and every other vertex,
and keeps its excursions round corners (of radius at most $Ms/\sin(\pi/2N)$) inside the $\rho$-balls. That holds once
$2Ms < \delta$ and $Ms/\sin(\pi/2N) < \rho$, so we take $s_0 = \min(\delta/2, \rho\sin(\pi/2N))/M$. This is (i).

(ii) The vertices of $\Pi_s$ are affine in $s$. Along a fixed itinerary each segment has a fixed direction and ends on lines that
move affinely in $s$, so its length is affine in $s$. (iii) Proposition~\ref{thm:A} gives $({\perp})$ wherever no signed relation holds.
Each of the $(3^p - 1)/2$ sign vectors up to sign gives an affine function of $s$, which either vanishes identically or has at
most one zero.
\end{proof}

If every prong of $T$ from $V$ meets a side at a right angle and no itinerary from $P$ or $R$ ends at a vertex, then the swapped
pairs of $\Pi_s$ are those of $T$, with the same lengths. So the hypothesis of Proposition~\ref{thm:A} passes from $T$ to small cuts.
This proves, for small cuts, what one sees numerically: cutting off a vertex that a swapped pair avoids keeps the pair, on a
whole interval of cut sizes.

When $T$ has property $({\perp})$, a different argument, which follows free orbits instead of lengths, removes both the
identical-relation clause and the finitely many exceptions of (iii), under a condition on $T$ alone (Theorem~\ref{lem:Kplus}).
Lemma~\ref{lem:K} asks less of $T$ (complete periodicity, not $({\perp})$), so neither result contains the other. Recall that a saddle connection of $F_\omega$ is \emph{blocked} if it meets a vertical arc at an interior point (Lemma~\ref{lem:four}(T)); the others are the $2p$ swapped connections. If $T$ has property $({\perp})$
it is completely periodic, and a \emph{$V$-arc} is a sub-path of a boundary component $\Gamma$ of a cylinder of $T$, taken on the
cylinder's side, from one occurrence on $\Gamma$ of a cone point over $V$ to the next (Figure~\ref{fig:cut}(b)).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_cut.pdf}
\caption{(a) The cut of \S\ref{sec:7.1}: the triangle $VPR$, with angles $(a, \beta, \gamma)\pi/N$ at $V, P, R$ (here $(2, 2, 3)\pi/7$), is
removed from the wedge at $V$. Near $V$, $\Pi_s$ is $s$ times a fixed region, and the cut lies in $B(V, Ms) \subset B(V, \rho)$.
(b) The proof of Theorem~\ref{lem:Kplus}(iv), on the surface of $T$: a boundary component $\Gamma$ of a cylinder $D$, with cone points
over $V$ (filled) and others (open). A $V$-arc $A$ runs from one cone point over $V$ to the next. If it contains a blocked
connection $\gamma$, the vertical arc through its midpoint $m_\gamma$ crosses $D$, and an orbit that leaves the ball at a cone point over
$V$ runs alongside $A$ as the leaf at offset $y$ and meets that arc at a right angle ($\times$).}\label{fig:cut}
\end{figure}

\begin{theorem}[small cuts keep $({\perp})$]\label{lem:Kplus}
Suppose $T$ has property $({\perp})$ and every $V$-arc contains a blocked connection. Then there is $s_2 > 0$ such that $\Pi_s$ has
property $({\perp})$, and so is completely periodic, for all $s \in (0, s_2)$. This applies in particular if $p(T) = 0$, or if
$T$ has property $({\perp})$ and no swapped connection ends at a cone point over $V$.
\end{theorem}

\begin{proof}
Let $\rho$ and $M$ be as in the proof of Lemma~\ref{lem:K}, and $w_0$ the least width of a cylinder of $T$. For each blocked
connection $\gamma$ on a cylinder boundary pick a point $m_\gamma$ where it crosses a vertical arc, and let $\eta > 0$ be less than the
distance from $m_\gamma$ to the ends of that arc and to the cone points. Let $B_s$ be the union of the closed balls $\bar B(v, Ms)$ over
the cone points $v$ over $V$. It contains every copy of the removed triangle, and outside it $X_{\Pi_s}$ and $X_T$ coincide. Take
$s < s_2 = \min(\rho, w_0, \eta)/(2M)$.

(i) If one leaf of a cylinder $D$ of $T$ meets a vertical arc, every leaf of $D$ does: the arc is a segment perpendicular to the
leaves whose endpoints are cone points, so it crosses all of $D$. Under $({\perp})$ every cylinder has such a leaf.

(ii) Suppose $({\perp})$ fails for $\Pi_s$, and take a regular point whose $\Pi_s$-orbit $O$ avoids the cone points and never meets a
vertical arc. (The free region is open, so the point can be taken generic.) If $O$ never entered $B_s$ it would be a leaf of a
cylinder of $T$, and by (i) it would cross a vertical arc outside $B_s$, which is also a vertical arc of $\Pi_s$. So $O$ enters $B_s$.

(iii) On $X$, a $\Pi_s$-orbit is a straight line of $X_T$ except where it crosses a copy of the cut $PR$, and each such copy lies in a
ball $\bar B(v, Ms)$. Between two crossings, the distance from $v$ is a convex function of time, so a visit to $\bar B(v, Ms)$ stays in
$B(v, \rho)$, where Lemma~\ref{lem:K}(1) bounds the number of crossings. After the last crossing (or, if there is none, along its entry line), $O$ is a straight line of $X_T$
through a point of $\bar B(v, Ms)$ with offset $0 < y \leq Ms$ from $v$ ($y \neq 0$ by genericity), and it leaves the ball.

(iv) A line of $X_T$ at offset $0 < y \leq Ms < w_0/2$ from $v$ lies in the cylinder $D$ of $T$ next to the outgoing separatrix from $v$
on its side, a connection on a boundary component $\Gamma$ of $D$, and it is the leaf of $D$ at distance $y$ from $\Gamma$. That leaf
passes each occurrence of a cone point on $\Gamma$ at distance $y$. It meets no other ball of $B_s$: a segment perpendicular to $\omega$
from the leaf to a separatrix of another cone point $c$ over $V$ would have length at most $Ms$, but such a segment meets a
cylinder boundary first at length $y$ (on $\Gamma$) or $h_D - y > Ms$, and after that must cross a whole cylinder, of width at
least $w_0 > Ms$. So $O$ next meets $B_s$ at the next occurrence over $V$ on $\Gamma$, after running alongside one $V$-arc $A$ at
offset $y$. By hypothesis $A$ contains a blocked connection $\gamma$. The leaf then crosses the vertical arc through $m_\gamma$ at distance
$y < \eta$ from $m_\gamma$, at a point whose distance from every cone point over $V$ exceeds $\eta - y \geq Ms$. That point lies outside
$B_s$, so it is a right-angle collision of $O$ with a side of $\Pi_s$, which is a contradiction.

For the last sentence: if $p(T) = 0$, Proposition~\ref{thm:A} gives $({\perp})$ and every connection is blocked. If no swapped connection
ends over $V$, the first connection of every $V$-arc starts over $V$ and is blocked.
\end{proof}

The proof gives $s_2 = \min(\rho, w_0, \eta)/(2M)$ explicitly. Here $\rho$ depends only on the geometry of $T$, $M \leq 1$ on the angles of
the cut, and $w_0$ (the least width of a cylinder of $T$) and $\eta$ (the distance from the chosen crossing points of blocked
connections with vertical arcs to the ends of those arcs and to the cone points) are read off the cylinder decomposition of
$F_\omega$ on $X_T$, which the exact flow decomposition of Appendix~\ref{app:B}, A.2, computes. We have not evaluated it on an example.

So when $T$ has $({\perp})$, in Lemma~\ref{lem:K}(iii) the exceptional case needs both an identical relation and a $V$-arc of $T$ made only of swapped
connections. The second condition depends on $T$ alone, not on the lengths or the cut direction. Neither lemma says anything
about large cuts. On the trapezoids below, the end where the cut approaches the opposite side ($D \to \infty$ in \S\ref{sec:7.2}) is where the changes
accumulate.

\subsection{Trapezoids}\label{sec:7.2}

Let $\Pi$ be a trapezoid with angles $(a_0, a_1, N - a_1, N - a_0)\pi/N$ at $V_0, \ldots, V_3$, $N$ odd, $\gcd(a_0, a_1, N) = 1$, and
$2a_0, 2a_1 < N$, so that $\sigma_0 = V_0V_1$ is parallel to $\sigma_2 = V_2V_3$ and both base angles are acute. Drop perpendiculars
from $V_3$ and $V_2$ to $\sigma_0$, with feet $B_L$ and $B_R$. This cuts $\Pi$ into a \emph{left cap} $V_0B_LV_3$, a right triangle with angle
$a_0\pi/N$ at $V_0$; a rectangle, the \emph{strip}; and a \emph{right cap} $B_RV_1V_2$, with angle $a_1\pi/N$ at $V_1$ (Figure~\ref{fig:trap}). Scale the height to $1$.
Up to similarity $\Pi$ is then determined by the length $D \in (0, \infty)$ of the strip, and the caps do not depend on $D$. The class
$C$ is the set of all odd multiples of $\pi/2N$.

A ray of $C$ entering a cap through its \emph{virtual side} (the side shared with the strip) either ends inside the cap, at a
vertex or at a right angle with a real side, or comes back out through the virtual side. The \emph{cap map} sends the
entry height and direction to the exit height and direction. It is piecewise affine (an isometry in the coordinate transverse to the ray) with finitely many pieces, whose
endpoints are exact algebraic numbers and which does not depend on $D$. The \emph{transfer graph} has a node $(Y, d)$ for
each cap $Y$ and direction $d \in C$ entering it. For each exit piece of the cap map from $(Y, d)$ with exit direction $d'$, it
has edges to $(Y', d')$ and $(Y', \bar d')$, where $Y'$ is the other cap and $\bar d'$ is the reflection of $d'$ in the strip's axis. (Which of
the two a ray reaches after crossing the strip depends on $D$.) If the graph is acyclic with longest path $\ell$, every ray
crosses the strip at most $\ell + 1$ times, for every $D$. Figure~\ref{fig:transfer} shows two transfer graphs.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_transfer.pdf}
\caption{Two transfer graphs, drawn by layers (the layer of a node is the length of the longest path ending at it). The node $L\,d$ or
$R\,d$ is the left or right cap with entering direction $d\pi/18$; edges leaving the left cap are blue, those leaving the right cap red.
(a) $(2, 3, 6, 7)\pi/9$: acyclic, with $\ell = 3$. (b) $(1, 3, 6, 8)\pi/9$ has the same right cap; its left cap, with angle $\pi/9$, sends no
ray back (Lemma~\ref{lem:C}), so $\ell = 1$.}\label{fig:transfer}
\end{figure}

\begin{lemma}[a $\pi/N$ cap absorbs]\label{lem:C}
Let the cap $Y$ have angle $\pi/N$ at its acute vertex $O$. Every ray of $C$ entering $Y$ through the virtual side meets a real side
at a right angle before leaving $Y$, except the ray through $O$. So if $a_0 = 1$ the transfer graph is acyclic with $\ell \leq 1$.
\end{lemma}

\begin{proof}
The $2N$ copies of $Y$ obtained by reflecting in its two real sides tile a regular $N$-gon $Q$ centred at $O$. Each edge of $Q$ is
made of two copies of the virtual side, the outward edge normals are the multiples of $2\pi/N$, and the vertices of $Q$ (images of
the other acute vertex) lie in the odd multiples of $\pi/N$. An entering ray unfolds to a chord of $Q$. Its direction is an odd
multiple of $\pi/2N$, so, since $N$ is odd, the normal $u$ from $O$ to its line is a multiple of $\pi/N$: an edge normal (an even
multiple) or a vertex direction (an odd multiple). In both cases the support function of $Q$ equals its radial function at $u$, so the foot $F$ of the
perpendicular from $O$ lies inside $Q$, on the chord. It lies on an image of the leg through $O$ (first case) or of the
hypotenuse (second case), both real sides, and the ray meets that copy at a right angle at $F$. Finally $F = O$ only if the line
passes through $O$.
\end{proof}

The strip's \emph{axis} is the direction of $\sigma_0$ and $\sigma_2$. A ray of $C$ crossing the strip at angle $\phi$ to the axis
rises or falls by $D\tan|\phi|$ in all, reflecting in $\sigma_0$ and $\sigma_2$ (the strip has height $1$); unfolded, it is a straight segment, and the number of
these reflections is its \emph{fold count}. Its exit height, and whether it leaves in direction $d$ or $\bar d$ (by the parity of the
fold count), depend on $D$ only through the \emph{twists} $D\tan(k\pi/2N)/2 \bmod 1$, $k$ odd. Call the part of a prong before it
first crosses the strip its \emph{stage-$0$} path. Recording the cap pieces and the fold counts in the strip, a vertex hit after $j \geq 1$ crossings is an equation
$\mu D = \xi + \zeta\cdot n$ with $n \in \mathbb{Z}^j$ the fold counts and $\mu, \xi, \zeta$ exact constants in $\mathbb{Q}(\cos(\pi/2N))$. Its solutions satisfying the
piece inequalities, taken closed, form a \emph{wall family}. (A vertex hit at stage $0$ is excluded by (H2) below.)

\begin{theorem}\label{thm:trap}
Suppose (H1) the transfer graph is acyclic, (H2) no stage-$0$ path ends at a vertex, and (H3) every wall family has $\mu \neq 0$. Then the
perpendicular class of the trapezoid has property $({\perp})$, and so is completely periodic, at every side length.
\end{theorem}

\begin{proof}
(i) By (H1) each prong crosses the strip at most $\ell + 1$ times, and each passage through a cap follows one of finitely many
pieces. So each prong follows one of finitely many paths, and there are finitely many wall families.

(ii) \emph{The set of wall points (which contains every $D$ at which a prong's word changes) is discrete in $(0, \infty)$.} A prong's word changes only where the prong passes through a vertex of $\Pi$. (At
$B_L$, $B_R$ and on the virtual sides nothing changes. A right-angle end changes only if its foot reaches the end of a real
side, and a right-angle hit on $\sigma_0$ reaching $B_R$ would run along $V_2B_R$, a passage of $V_2$.) Each such $D$ belongs to a wall family: if the
prong passes $B_L$ or $B_R$ at an intermediate stage, both adjacent pieces leave at height tending to $0$ in directions $d$, $\bar d$ that
fold alike, so the trajectory is the endpoint limit of either adjacent family, and a later vertex hit satisfies that family's
equation with the inequalities closed. On a compact $[D_1, D_2] \subset (0, \infty)$ each stage height lies in $[0, 1]$, which bounds each
fold count, uniformly for $D \in [D_1, D_2]$, given the earlier ones. So only finitely many lattice points occur, and by (H3) each gives at most one $D$.

(iii) Off the set of wall points no prong ends at a vertex: a vertex hit lies on a wall family, none at stage $0$ by (H2), and none
identically in $D$ by (H3). So $p = 0$, and $({\perp})$ holds by Proposition~\ref{thm:A}.

(iv) With $\kappa = \cot(a_0\pi/N) + \cot(a_1\pi/N)$, the family $\Pi_t$, $t = 1/(D + \kappa)$, scaled to a base of length $1$, has sides
$1$, $t/\sin(a_1\pi/N)$, $1 - \kappa t$, $t/\sin(a_0\pi/N)$, affine in $t$. The saddle connections of $F_\omega$ are
prongs ending at vertices, or a prong and its reverse joined at a right angle, so the change set of Lemma~\ref{lem:flux} lies in
the set of wall points of (ii). Fix $t^\ast$. By (ii) and (iii), $({\perp})$ holds on a punctured neighbourhood of $t^\ast$ that misses it. If $X_{t^\ast}$
had a free region, Lemma~\ref{lem:flux}(ii) would make $t^\ast$ a limit of the change set. So $\cF = \emptyset$ at $t^\ast$, and $({\perp})$ holds
by Lemma~\ref{lem:inv}(e).
\end{proof}

The theorem needs no computation of lengths. In particular, on a wall where two swapped pairs of equal length meet, $({\perp})$
still holds.

Hypotheses (H2) and (H3) need no computation when rays cross the strip at most twice. To see this, develop a cap $Y$ around its acute
vertex $O$, with angle $c\pi/N$ ($c = a_0$ or $a_1$). Reflecting $Y$ repeatedly in its two real sides, both of which pass through $O$, gives
copies of $Y$ around $O$. Use polar coordinates $(r, \psi)$ about $O$ with $\psi \in \mathbb{R}$ (an angle on the universal cover of the punctured
plane), and let $\psi = 0$ be the ray from $O$ to the foot $B$ of $Y$ ($B = B_L$ or $B_R$). The real sides of the copies lie on the rays
$\psi \in (c\pi/N)\mathbb{Z}$. The copies of the virtual side are the segments at distance $|OB|$ from $O$ with feet at $\psi \in (2c\pi/N)\mathbb{Z}$, and their
endpoints, the copies of the other acute vertex of $Y$, lie at $\psi \in (c\pi/N)(2\mathbb{Z} + 1)$. Let $\Omega$ be the region bounded by the virtual
side copies (Figure~\ref{fig:omega}). A billiard path in $Y$ develops to a straight segment in $\Omega$. Any part of $\Omega$ with $\psi$ in an interval of length less
than $\pi$ develops isometrically onto a convex plane polygon: its angle at $O$ is less than $\pi$, its angles at the copies of the
acute vertex are $\pi - 2c\pi/N$, and its angles at the copies of $B$ are $\pi$.

\begin{lemma}[symmetric chords]\label{lem:chord}
Let $\ell$ be a segment in $\Omega$, not through $O$, whose direction is in $C$ and whose endpoints lie on $\partial\Omega$, at angles $\psi_1 < \psi_2$. Let $F$ be the foot of
the perpendicular from $O$ to the line of $\ell$, at angle $\psi_F$. If $\psi_1 < \psi_F < \psi_2$ and $\psi_F \in (c\pi/N)\mathbb{Z}$, then the billiard path
along $\ell$ meets a real side of $Y$ at a right angle at $F$, before it reaches either end of $\ell$.
\end{lemma}

\begin{proof}
A line subtends an angle less than $\pi$ at $O$, so $\psi_2 - \psi_1 < \pi$, and the part of $\Omega$
over $[\psi_1, \psi_2]$ is a convex polygon containing $\ell$, and $F \in \ell$. Inside $\Omega$ the ray $\psi = \psi_F$ is a copy of a real side, from $O$ to
$\partial\Omega$. The segment $\ell$ crosses it at $F$, perpendicularly.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig3.pdf}
\caption{The trapezoid $(1, 2, 5, 6)\pi/7$. (a) The left cap, the strip of length $D$ and the right cap. A perpendicular launch
from $\sigma_1$ crosses the strip, enters the left cap through its virtual side, and meets $\sigma_0$ there at a right angle.
(b) The left cap (shaded) has angle $\pi/7$ at $O = V_0$; its $14$ images under the reflections in its two real sides tile a
regular heptagon (Lemma~\ref{lem:C}). The part of the path in the cap unfolds to the solid chord, and the foot $F$ of the
perpendicular from $O$ lies on an image of a real side, where the path meets that side at a right angle
(Lemma~\ref{lem:chord} with $c = 1$).}\label{fig:trap}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=0.5\textwidth]{fig_omega.pdf}
\caption{The developed region $\Omega$ of a cap $Y$ with angle $c\pi/N$ at $O$, for $c = 2$, $N = 7$, over $\psi \in [-c\pi/N, 2c\pi/N]$: three
copies of $Y$ ($Y$ darker), the real sides on the rays $\psi \in (c\pi/N)\mathbb{Z}$ (solid), the copies of the virtual side (dashed)
with feet $B$, $B'$ at $\psi \in (2c\pi/N)\mathbb{Z}$, and the copies of the other acute vertex $V$ at the odd multiples of $c\pi/N$. A
chord in a direction of $C$ whose foot $F$ lies at $\psi_F = c\pi/N$ meets the real-side copy there at a right angle
(Lemma~\ref{lem:chord}). Figure~\ref{fig:trap}(b) is the case $c = 1$, where the $2N$ copies tile a regular $N$-gon; for $c \geq 2$
they wind $c$ times around $O$, which is why $\psi$ is taken on the universal cover.}\label{fig:omega}
\end{figure}

\begin{lemma}\label{lem:B}
Every acute-base trapezoid satisfies (H2): no stage-$0$ path ends at a vertex.
\end{lemma}

\begin{proof}
A prong from $V_2$ or $V_3$ that starts into the strip has an empty stage-$0$ path. The prong from $V_2$ (or $V_3$) straight down
the virtual side, whose direction is in $C$ (it is perpendicular to $\sigma_0$) and lies inside the obtuse angle since $2a_i < N$, meets
$\sigma_0$ at a right angle at $B_R$ (or $B_L$), which is not a vertex. A prong from the acute vertex $O$ of a cap
develops to a ray from $O$ in a direction of $C$. Its angle $\psi$ is not in $(c\pi/N)\mathbb{Z}$, since plane directions with $\psi \in (c\pi/N)\mathbb{Z}$ are
multiples of $\pi/N$ while directions of $C$ are odd multiples of $\pi/2N$. So the ray meets neither a real side nor a copy of the
other acute vertex, and it leaves the cap through an interior point of the virtual side. A prong from the other acute vertex
$V$ into the cap ($V = V_2$ or $V_3$) starts at the corner of $\Omega$ at $\psi = c\pi/N$. It cannot reach $O$, because the line $VO$ is a side. If it
reached another copy of $V$, at $\psi = (2j + 1)c\pi/N$, the two ends would be at the same distance from $O$, so the foot $F$ would be at
the middle angle $\psi_F = (j + 1)c\pi/N$, and by Lemma~\ref{lem:chord} the path would end at a right angle first.
\end{proof}

\begin{lemma}\label{lem:Ctwo}
A wall family in which the prong crosses the strip once or twice has $\mu \neq 0$.
\end{lemma}

\begin{proof}
Develop along the prong, with the prong in the fixed direction $\omega$. Crossing the strip for the $i$th time translates everything
after it by $Du_i$, where $u_i$ is the unit vector along the strip's axis in that copy, oriented along the motion, so that
$\langle u_i, \omega\rangle > 0$. The condition that the target vertex lies on the line of the prong is therefore affine in $D$, with
$D$-coefficient a non-zero multiple of $\sum_i \operatorname{Im}(\bar\omega u_i)$. So $\mu = 0$ if and only if $\sum_i \sin\phi_i = 0$, where $\phi_i \in (-\pi/2, \pi/2)$
is the angle from $\omega$ to $u_i$. With one crossing, $\sin\phi_1 \neq 0$ because no direction of $C$ is a side direction.

With two crossings, $\sin\phi_1 + \sin\phi_2 = 0$ forces $\phi_2 = -\phi_1$: the two axis vectors are mirror images in the line of the prong.
Between the crossings the prong passes through a cap $Y$, entering through the virtual side and leaving through a copy of
it with foot at $\psi = \nu \in (2c\pi/N)\mathbb{Z}$. Develop around $O$. Then $u_1$ is the inward normal of the edge of $\Omega$ with foot at $\psi = 0$, and
$u_2$ is the outward normal of the edge with foot at $\psi = \nu$. The reflection in the line $L$ through $O$ perpendicular to the prong
maps the prong's line to itself and, because $\phi_2 = -\phi_1$, maps the first edge's line to the second's. So it exchanges the
entry and exit points, and the foot $F$ of the perpendicular from $O$ lies on $L$, between them. Its angle $\psi_F$ is within $\pi/2$ of
both the entry angle, which lies in $(-c\pi/N, c\pi/N)$, and the exit angle, which lies in $(\nu - c\pi/N, \nu + c\pi/N)$; and $L$ has angle
$\nu/2$ modulo $\pi$. Since $2c\pi/N < \pi$, this forces $\psi_F = \nu/2 \in (c\pi/N)\mathbb{Z}$. By Lemma~\ref{lem:chord} the prong meets a real side of $Y$ at a
right angle at $F$ and never leaves $Y$, which is a contradiction.
\end{proof}

\begin{theorem}\label{thm:trap2}
If the transfer graph is acyclic with $\ell \leq 1$, so that every ray of $C$ crosses the strip at most twice, then the trapezoid has
property $({\perp})$, and so is completely periodic, at every side length. In particular this holds for every trapezoid
\[ (1,\ a,\ N - a,\ N - 1)\,\pi/N, \qquad N \text{ odd},\ 1 \leq a < N/2. \]
\end{theorem}

\begin{proof}
(H1) holds by assumption, (H2) by Lemma~\ref{lem:B}, and (H3) by Lemma~\ref{lem:Ctwo}, so Theorem~\ref{thm:trap} applies. For $a_0 = 1$, use
Lemma~\ref{lem:C}.
\end{proof}

\begin{remark}[a finite list; computer-assisted]\label{cor:trap}
Among the $78$ trapezoid angle vectors $(a_0, a_1, N - a_1, N - a_0)$, $a_0 \leq a_1$, with $N$ odd, $5 \leq N \leq 15$, $\gcd(a_0, a_1, N) = 1$ and
$2a_1 < N$, exactly $32$ have an acyclic transfer graph, and all $32$ satisfy (H2) and (H3). These are the $27$ with $a_0 = 1$, together
with
\[ (2, 3, 6, 7)/9,\ (3, 4, 5, 6)/9,\ (2, 5, 8, 11)/13,\ (3, 4, 9, 10)/13,\ (3, 5, 10, 12)/15 \]
(with $\ell = 3, 5, 5, 7, 5$). For each of these $32$ angle vectors, every trapezoid has property $({\perp})$: for the $27$ by Theorem~\ref{thm:trap2}, and for
the other five by Theorem~\ref{thm:trap} together with the finite exact computation described below (Table~\ref{tab:comp}, row 7).
\end{remark}

The $27$ with $a_0 = 1$ are covered by Theorem~\ref{thm:trap2} at every odd $N$. For the other five, (H2) holds by Lemma~\ref{lem:B}, and
(H1) and (H3) are the output of a finite exact computation that enumerates the wall families of each graph ($3102$ of them for
$(3, 4, 9, 10)/13$). Lemma~\ref{lem:Ctwo} does not reach families with three or more crossings. The other $46$ graphs are cyclic, and
there the theorem says nothing. The only
non-isosceles trapezoid with a known free shape, $(2, 7, 8, 13)\pi/15$ (free cylinders at the shapes found; Table~\ref{tab:comp}, row 10), is among them, as
are the isosceles ones with non-periodic shapes, such as $(2, 2, 7, 7)\pi/9$ and $(7, 7, 8, 8)\pi/15$.

\begin{remark}\label{rem:trap}
(a) For $a_0 = 1$, $2 \leq a_1 < N/2$ and $N \leq 13$ ($15$ angle vectors) more is true: $p \leq 1$ at every side length. A one-crossing
wall family is an arithmetic progression in $D$, and a two-crossing family is the image of the lattice points of a strip
in $\mathbb{Z}^2$. Solving exactly for the meetings of every pair of families (a finite exact computation; Table~\ref{tab:comp}, row 8)
shows that two families meet only when one is the reverse of the other.
(b) The isosceles members $(1, 1, N - 1, N - 1)\pi/N$ show that this computation can detect a meeting. There, two mirror-image
diagonals, $V_0 \to V_2$ and $V_1 \to V_3$, lie on the same progression, so $p = 2$ with equal lengths and Proposition~\ref{thm:A} says nothing.
Theorem~\ref{thm:trap} still gives $({\perp})$, and a high-precision evaluation of the area of the free region at
these walls confirms it (row 9). Two equal mirror diagonals bounding a free cylinder, the kite failure of Remark~\ref{rem:01}, would have
shown up there.
\end{remark}

\section{Open problems}\label{sec:9}

\textbf{1. Is $({\perp})$ generic?} By Proposition~\ref{thm:B}, for fixed odd-$N$ angles $({\perp})$ holds for almost every side-length vector
unless it fails on an open set. Every failure we know occurs at countably many shapes of its angle family (Remark~\ref{rem:01}, Theorem~\ref{thm:C}). \emph{Does $({\perp})$, and hence complete periodicity, hold for almost every polygon with given odd-$N$ angles?}
By Proposition~\ref{thm:B} and its proof an open failure would need a free region whose frontier connections all persist, with a signed
relation among their lengths holding identically. On five trapezoid families with cyclic transfer graphs, in floating-point samples
(Table~\ref{tab:comp}, row 11), the fraction with a prong longer than $L$ does not level off, as an open bad set would
make it; on the two with a measurable tail it decays like $1/L$, the rate Lemma~\ref{lem:flux} predicts near isolated failures. In the first case, the parallelogram
$(5, 2, 5, 2)\pi/7$, the failures accumulate at the rhombus (Proposition~\ref{prop:para}). \emph{Do they occur, for every side ratio $\rho$,
only at $\rho = p/q$ with $|p - q| \leq 3$?}

\textbf{2. The onset.} \emph{Conjecture: for odd $N$ with $6ma < N < 14ma$ and $\gcd(a, N) = 1$, the perpendicular class of $S_1(m; a\pi/N)$
is completely periodic}, so that the bound $mx < \pi/14$ of Theorem~\ref{thm:C} is sharp. It holds at every point computed, and at the first
admissible $N > 14ma$ the class is not completely periodic (Table~\ref{tab:comp}, row 5). At all but six of the points computed the swapped pairs
are exactly the run of Remark~\ref{rem:onset}; the six, all with $a = 1$ and $3 \mid N$, carry the run and up to four further pairs. Just above
the edge one new swapped pair appears, carrying one signed relation with the same sign pattern at each $N$ measured. By
Remark~\ref{rem:onset} the conjecture follows wherever the run is all the swapped pairs and $p_{\mathrm{run}} \leq d_N$. What is missing is a proof that
the run is complete (outside the six exceptions), perhaps by an analysis of the passages across the fan like Lemma~\ref{lem:mirror}, and
the $N$ at which the run is $\mathbb{Q}$-dependent.

\textbf{3. Trapezoids with more crossings.} Lemma~\ref{lem:Ctwo} gives $\mu \neq 0$ for walls with at most two crossings of the strip. With
three or more, $\sum_i \sin\phi_i = 0$ has no symmetry to exploit. \emph{Is (H3) of Theorem~\ref{thm:trap} automatic for every acyclic transfer
graph? Which acyclic graphs occur?} And on the $46$ cyclic graphs with $N \leq 15$, does $({\perp})$ hold at every side length except at
isolated free shapes, as on $(2, 7, 8, 13)\pi/15$?

\textbf{4. Other non-periodic families.} The series $S_2(m) = (N - 2m - 2, 4m, N - 2m, 2)\pi/N$ appears non-periodic for $N \geq 16m - 1$, with
non-periodic components of genus $m$ rather than tori (Table~\ref{tab:comp}, row 12), so the method of Theorem~\ref{thm:C} does not apply.
\emph{Is there a proof of non-periodicity for minimal components of growing genus?}

\appendix
\section{The computations}\label{app:B}

This appendix describes the exact check of the proof of Theorem~\ref{thm:C} (A.1) and the exact flow decomposition (A.2), and
Table~\ref{tab:comp} (A.3) lists every computation in the text, with its method and the statement it supports. Only rows 7 and 8 enter a
statement, the computer-assisted Remarks~\ref{cor:trap} and~\ref{rem:trap}(a); the others check a proof, illustrate, or give evidence
for an open problem, and no theorem rests on any of them. \emph{Code availability.} The programs and their outputs are deposited at
\url{https://github.com/josh-boorstein/billiards}, directory \texttt{odd\_polygons/}, whose manifest maps each one to the statement
it supports; \texttt{run\_all.py} reruns them and checks every record against the figures printed here. The version used here is
release v1.7, archived at Zenodo as \href{https://doi.org/10.5281/zenodo.24986720}{doi:10.5281/zenodo.24986720}.

\subsection*{A.1 The exact check of Theorem~\ref{thm:C}}
The proof of Theorem~\ref{thm:C} is by hand. As a check, the two cycles of visits are traced in exact arithmetic with the computer
algebra system SymPy \cite{SymPy}. Points are elements of $\mathbb{Q}(i)(z)$ with $z = e^{i\theta}$ a formal variable (complex conjugation $z \mapsto 1/z$,
$i \mapsto -i$), with $V_0 = 0$, $V_2 = 1$, and the mirror base applied after each visit. Both cycles return to state $S_6$ with the shifts
$h_1 - h_0$ and $-h_0$, as identities in $z$. Every realisability condition is checked: each hit parameter in $(0, 1)$ on its side and
each segment of positive length, at both ends of each range, $126$ conditions in all. Of these, $16$ vanish identically (the paths
through $V_0$ and $V_2$ that bound the ranges). The other $110$ are real rational functions of $z$, positive at $\theta = \pi/28$, whose
irreducible factors have no zero on the arc $0 < \theta < \pi/14$ (Sturm's theorem in $\cos\theta$). The factors are $\cos 2\theta$, $\cos 4\theta$,
$2\cos 2\theta - 1$, $2\cos\theta \pm 1$, $\cos 5\theta/\cos\theta$, $\cos 7\theta/\cos\theta$, and $2\cos 4\theta + 2\cos 2\theta - 1$, $4\cos 4\theta - 8\cos 2\theta + 5$ and
$2\cos 6\theta - 6\cos 4\theta + 10\cos 2\theta - 5$, the last three positive since $\cos 2\theta > \cos(\pi/6)$. The factor $\cos 7\theta/\cos\theta$ vanishes at
$\theta = \pi/14$, in exactly the conditions (C4) and (C5) at $w = 0$.

\subsection*{A.2 Exact flow decomposition}
The onset census of Problem~2, the examples of Remarks~\ref{rem:01}, \ref{rem:ear} and~\ref{rem:fold} and the measurements in \S\ref{sec:7} use an exact decomposition of the flow $F_\omega$ of a rational polygon whose side lengths lie in a
cyclotomic field. The first return to the union of the sides is an interval exchange with lengths in $\mathbb{Q}(\zeta_{4NM})$ for an integer $M$ chosen so that the side lengths lie
there (for instance $M = 2$ for the side ratio $\sqrt 2$ at $N = 7$), computed exactly. We use our own exact-arithmetic port of the decision procedure of the program \texttt{intervalxt} \cite{DRixt}, \cite[\S 3]{DR24}:
Zorich-accelerated Rauzy induction \cite{Rau79, Zor96}, splitting a reducible permutation and merging along saddle connections, with a component
recorded as a cylinder when it is reduced to a single interval. A component is certified to have no periodic orbit as follows: a periodic orbit would give a non-negative integer relation among the translation vectors, and an
integer vector with positive inner product with every translation vector excludes one. A floating-point linear program
searches for that vector, and its inequalities are then verified in exact integer arithmetic. Return times are carried through the induction, and the identity
$\sum_j h_j\lambda_j = L$ \cite{Kac47} is checked exactly on every run. Property $({\perp})$ is read off exactly: a free cylinder is one that crosses no vertical arc. On triangles the
program agrees with our triangle program, which builds the surface independently, and on the kite $(41, 15, 67, 15)\pi/69$ it finds $66$ cylinders and
$4$ components with no periodic orbit.

\subsection*{A.3 Every computation in the text}
Angles are in units of $\pi$ throughout the table.

\begin{table}[!htbp]
\centering\scriptsize\setlength{\tabcolsep}{3pt}
\makebox[\textwidth][c]{\begin{tabular}{@{}>{\raggedright}p{0.036\textwidth}>{\raggedright}p{0.180\textwidth}>{\raggedright}p{0.288\textwidth}>{\raggedright}p{0.168\textwidth}>{\raggedright}p{0.282\textwidth}>{\raggedright\arraybackslash}p{0.150\textwidth}@{}}
\toprule
 & where & object & method & outcome & role\tabularnewline
\midrule
1 & proof of Thm~\ref{thm:C} & the two cycles of visits; $126$ hit conditions & exact, one variable (A.1) & identities hold; $16$ conditions vanish, $110$ are positive & checks a hand proof\tabularnewline
2 & Rem.~\ref{rem:01}(b) & kites, e.g.\ the rhombus $(3,2,3,2)/5$; $(2,4,5,7)/9$ & exact at the rhombus; $130$ digits at $(2,4,5,7)/9$ & free cylinders at isolated shapes & illustration\tabularnewline
3 & Prop.~\ref{prop:para}, Problem 1 & the parallelogram $(5,2,5,2)/7$: all $555$ ratios $p/q$ in lowest terms with $p, q \leq 30$; $2\cos(2\pi/7)$, $1 + 2\cos(4\pi/7)$ and their sum; $\sqrt 2$, $1/\sqrt 2$; $69$ further ratios, $23$ of them irrational, up to $q = 1000$ & exact (A.2; $M = 2$ at $\sqrt 2$); high-precision tracing & free cylinders exactly when $|p - q| \leq 3$, two of them, of the period of Prop.~\ref{prop:para} and transversal fraction $1 - |p - q|/\delta$; none at an irrational ratio & checks Prop.~\ref{prop:para}; evidence (Problem 1)\tabularnewline
4 & Rem.~\ref{rem:ear} & $54$ ears $(N-6ma, 8ma, N-2ma)/2N$, $(m,a) = (1,1)$, $(2,1)$, $(1,2)$, $(3,1)$, odd $N \leq 63$, in lowest terms; $S_1(m; \pi/N)$ at the $43$ with $a = 1$ & exact (A.2) & each ear: cylinders only; each $S_1$: components with no periodic orbit & illustration\tabularnewline
5 & Problem 2 & $S_1(m; a\pi/N)$, $6ma < N < 14ma$, $\gcd(a,N) = 1$, $m \leq 5$, $a \leq 3$, $ma \leq 9$ ($188$); the first admissible $N > 14ma$ ($12$ pairs) & exact (A.2) & all $188$ completely periodic, all $12$ not; swapped pairs = the chord run at $182$ (six exceptions, $a = 1$, $3 \mid N$); one new pair above the edge, same signs & evidence\tabularnewline
6 & Rem.~\ref{rem:fold} & the kite $(119,45,45,45)/127$, doubled from $(45,90,119)/254$ & exact (A.2) & cylinders and $4$ components with no periodic orbit & illustration\tabularnewline
7 & Rem.~\ref{cor:trap} & the $78$ trapezoid angle vectors with $N \leq 15$: transfer graphs and wall families ($3102$ for $(3,4,9,10)/13$) & exact enumeration & $32$ acyclic, all with (H2), (H3); (H1), (H3) for the five with $a_0 \geq 2$ & part of a statement\tabularnewline
8 & Rem.~\ref{rem:trap}(a) & $15$ angle vectors, $a_0 = 1$, $N \leq 13$: meetings of wall families & exact & two families meet only when one is the reverse of the other & part of a statement\tabularnewline
9 & Rem.~\ref{rem:trap}(b) & $(1,1,N-1,N-1)/N$, $N = 5, 7, 9$, walls with $D \in [0.05, 6]$ & $50$-digit floating point & free region of area $0$ & control for row 8\tabularnewline
10 & \S\ref{sec:7.2}, Problem 3 & $(2,7,8,13)/15$ & bisection of the change set, high precision & free cylinders at the shapes found & illustration\tabularnewline
11 & Problem 1 & five trapezoid families with cyclic transfer graphs, $N \leq 15$ & floating point, twists sampled uniformly & prong-length tail does not level off; $\sim 1/L$ on two & evidence\tabularnewline
12 & Problem 4 & $S_2(m) = (N-2m-2, 4m, N-2m, 2)/N$, $m = 2, 3, 4$ & exact (A.2) & no periodic orbit in some components for $N \geq 16m - 1$; genus $m$ & evidence\tabularnewline
\bottomrule
\end{tabular}}
\caption{The computations in the text. ``Exact (A.2)'' is the flow decomposition of Appendix~\ref{app:B}, A.2. Rows 7 and 8 are part of the
computer-assisted statements of Remarks~\ref{cor:trap} and~\ref{rem:trap}(a); the others are not used in any proof.}\label{tab:comp}
\end{table}

\section*{Use of AI}
This paper --- its text, its proofs and the code it deposits (Appendix~\ref{app:B}, \emph{Code availability}) --- was drafted by an AI
system (Claude, Anthropic) working under the author's direction, and checked by independent AI review
passes and by the exact computations described in Appendix~\ref{app:B}. The author has read parts of it
in detail and takes responsibility for its content.

\end{document}